\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Exponential-algebraic closedness implies quasiminimality for the Carlitz exponential},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 22, 2026},
  pdfkeywords={Carlitz exponential, quasiminimality, exponential-algebraic closedness, Ax-Schanuel, Drinfeld modules, positive characteristic},
  hypertexnames=false
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\ki}{k_\infty}
\newcommand{\kbar}{\bar k}
\newcommand{\pit}{\widetilde{\pi}}
\newcommand{\Ahat}{\widehat{A}}
\newcommand{\Dhat}{\widehat{\mathcal D}}
\newcommand{\Drat}{\mathcal{D}_{\mathrm{rat}}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Loc}{\operatorname{Loc}}
\newcommand{\Zcl}{\operatorname{Zcl}}

\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\LM}{\operatorname{LM}}
\newcommand{\ldim}{\operatorname{ldim}}

\newcommand{\AS}{\wp}
\newcommand{\defeq}{\coloneqq}

\newcommand{\Kb}{\overline{K}_\Lambda}
\newcommand{\Kum}{\mathcal K}

\title[Quasiminimality for the Carlitz exponential]{Exponential-algebraic
closedness implies quasiminimality\\ for the Carlitz exponential}
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 2, December 22, 2026}

\begin{document}

\begin{abstract}
Let $\Fq$ be a finite field, $A=\Fq[\theta]$ and $k=\Fq(\theta)$, let $\Ci$
be the completion of an algebraic closure of $\Fq((1/\theta))$, and let
$e_C$ be the Carlitz exponential.  We prove that if the exponential field
$(\Ci;+,\cdot,e_C)$ is exponentially-algebraically closed, then it is
quasiminimal: every subset of $\Ci$ definable with parameters is countable or
co-countable.  This is the positive-characteristic counterpart of the theorem
of Bays and Kirby for the complex exponential field, and, as there, no
Schanuel-type hypothesis on $e_C$ is assumed.  Three ingredients of the
characteristic-zero argument fail or are unavailable for $e_C$, and we
replace them.  First, $\Ci$ is perfect, so it has no nonzero derivations; we
prove an Ax-type functional inequality for the formal Carlitz exponential over
any algebraically closed field containing $k$, using formal Taylor maps and a
principal-part computation for the Carlitz factorials at primes of large
degree, which returns $k$-linear rather than $k^{\mathrm{perf}}$-linear
relations.  Second, we prove that Kummer theory for the Carlitz module is open
over algebraically closed fields of constants, by the Artin--Schreier pairing
between Carlitz torsion and the torsion of the adjoint.  Third, genericity of
solutions over an arbitrary countable field fails for $e_C$, and we prove
instead a genericity theorem for the moving loci that occur in a
back-and-forth system over a countable analytically closed base.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{Setting}
Let $\Fq$ be a finite field with $q$ elements and characteristic $p$, let
$A=\Fq[\theta]$, $k=\Fq(\theta)$ and $\ki=\Fq((1/\theta))$, and let $\Ci$ be
the completion of an algebraic closure of $\ki$.  The Carlitz exponential
\[
  e_C(z)=\sum_{j\ge0}\frac{z^{q^j}}{D_j},\qquad
  D_0=1,\quad D_j=\bigl(\theta^{q^j}-\theta\bigr)D_{j-1}^{\,q},
\]
is an entire $\Fq$-linear surjective function on $\Ci$ with kernel $\pit A$,
and $e_C(az)=C_a(e_C(z))$ for $a\in A$, where $a\mapsto C_a$ is the Carlitz
module, $C_\theta(Y)=\theta Y+Y^q$ \cite{Car35,Gos96,Tha04}; see
\cite[\S2.2]{BP20}.
We study the exponential field $(\Ci;+,\cdot,e_C)$.

\subsection{Quasiminimality}
Zilber conjectured that the complex exponential field
$\mathbb C_{\exp}=(\mathbb C;+,\cdot,\exp)$ is \emph{quasiminimal}: every subset
of $\mathbb C$ definable with parameters is countable or co-countable
\cite{Zil05}.
Bays and Kirby proved that $\mathbb C_{\exp}$ is quasiminimal if it is
exponentially-algebraically closed \cite[Theorem~1.5]{BK18}, without assuming
Schanuel's conjecture; exponential-algebraic closedness asks that every free
and rotund algebraic subvariety of $\Ga^n\times\mathbb G_m^n$ meet the graph
of $\exp$.  Their argument builds on Zilber's pseudo-exponentiation
\cite{Zil05}, on the work of Kirby and Zilber on exponentially closed fields
\cite{KZ14}, and on the theory of quasiminimal excellent classes, whose
excellence axiom Bays, Hart, Hyttinen, Kes\"al\"a and Kirby showed to follow
from the others \cite{BHHKK14}.

For the Carlitz exponential the integers are replaced by $A$, acting on inputs
by multiplication and on outputs through the Carlitz module.  For $a\in A^n$,
$x,y\in\Ci^n$ and an $r\times n$ matrix $M$ over $A$ write
$a\cdot x=\sum_ia_ix_i$, $C_a(y)=\sum_iC_{a_i}(y_i)$ and
$[M](x,y)=(Mx,C_My)$, where the entries of $C_My$ are the $C_{a}(y)$ for the
rows $a$ of $M$.
Only matrices over $A$ occur: $A$ is the endomorphism ring of the Carlitz
module over $\Ci$ (the additive polynomials over $\Ci$ that commute with
$C_\theta$ are exactly the $C_a$, $a\in A$, by the first step of the proof
of \Cref{lem:centralizer} with $B=\Ci$; see also \cite[\S2.4]{BP20}), and by Theorem~B below a formal germ of the
graph of $e_C$ whose Zariski closure is too small satisfies a $k$-linear
relation among its inputs.
Exponential-algebraic closedness for $e_C$
(\Cref{def:datum}) asks that every generic, free and rotund datum $(x,y)$ of
the critical dimension over a finitely generated field $K_0$ have a point
$(z,e_C(z))$ on its locus over $K_0$; this property was called existential
closedness in \cite[Definition~13.1]{Bak26}.  In \cite{BK18}
exponential-algebraic closedness is formulated for free and rotund varieties
of arbitrary dimension; \Cref{def:datum} asks only for data of the critical
dimension.  The locus of such a datum over the algebraic closure of $K_0$ in
$\Ci$ is an irreducible free and rotund variety of dimension $n$ (by
\Cref{lem:translate}, applied over a finite extension of $K_0$ over which
this locus is defined), so \Cref{def:datum} follows from the condition that
every irreducible free and rotund Zariski-closed subset of $\Ci^{2n}$ has a
graph point, the analogue for $e_C$ of the condition of \cite{BK18}; Theorem~A
therefore holds under that condition as well.

\begin{theoremA}[\Cref{thm:A}]
If $(\Ci,e_C)$ is exponentially-algebraically closed
\textup{(}\Cref{def:datum}\textup{)}, then the structure
$(\Ci;+,\cdot,e_C)$ is quasiminimal: every subset of $\Ci$ that is definable,
with parameters, by a first-order formula in the language of rings expanded by
a unary function symbol for $e_C$ is countable or co-countable.
\end{theoremA}

Theorem~A is an implication.  Whether $(\Ci,e_C)$ is
exponentially-algebraically closed is open, as is the corresponding question
for $\mathbb C_{\exp}$.  The proof of Theorem~A uses no Schanuel-type
hypothesis on the values of $e_C$, such as the property conjectured by Denis
in the form stated by Pellarin \cite[Conjecture~2.1]{Pel17}, and no
transcendence result about those values.

\subsection{What changes in characteristic \texorpdfstring{$p$}{p}}
The architecture of the proof is that of Bays and Kirby: a countable base
closed under the relevant analytic operations, a predimension relative to
that base, a back-and-forth system of partial isomorphisms between finitely
generated strong extensions, and uniqueness of the generic type.  Three
ingredients of the characteristic-zero argument have to be replaced.

\emph{Functional transcendence.}  In characteristic zero the input is Ax's
theorem \cite{Ax71}, proved with derivations.  The field $\Ci$ is perfect, so
every derivation of $\Ci$ vanishes; and even formally, $e_C'(X)=1$, so the
nonzero entire function $e_C(X)-X$ has identically zero derivative.  We prove
the following inequality, for the formal power series $e_C$ with coefficients
in $k$, over an arbitrary algebraically closed field.

\begin{theoremB}[\Cref{thm:Ax}]
Let $C$ be an algebraically closed field containing $k$, and let $\mathcal W$
be an irreducible formal germ at the origin of affine space over $C$ with
coordinates $(X,Y,Z)$, where $X$ and $Y$ have length $n$ and $Z$ is a further
finite list of coordinates.  Suppose that $Y=e_C(X)$ on $\mathcal W$ and that no
nonzero $k$-linear combination of $X_1,\dots,X_n$ vanishes on $\mathcal W$.
Then the Zariski closure of $\mathcal W$ has dimension at least
$n+\dim\mathcal W$.
\end{theoremB}

The proof has two parts.  The first replaces derivations by formal Taylor
maps in all Frobenius orders and shows that a failure of the inequality
forces an additive relation on the algebraic subgroup generated by the
Zariski closure (\Cref{lem:formal}); in substance this is the case of vector
groups of Kowalski's positive-characteristic Ax theorem
\cite[Theorem~1.11(2), Theorem~3.7 and Proposition~4.5]{Kow19}.
The second part is specific to $e_C$ and is where its arithmetic enters.  A
general statement of this kind cannot hold for all additive power series: the
series $\sum_{j\ge0}Z^{q^j}$ satisfies an algebraic equation, so its graph is
an algebraic curve.  Kowalski's Ax--Schanuel theorems concern additive power
series with constant coefficients, and he notes that his methods do not apply
to the Carlitz exponential \cite[\S6.2]{Kow12}.
We reduce a failure of Theorem~B to an identity $\rho(Q-e_CP)=0$ between
matrices of additive power series, and exclude it by computing principal
parts of the reciprocals of the Carlitz factorials at primes of large degree
(\Cref{lem:matrix}).  The derivative of the varying prime separates the
inseparable contributions, so that the relation obtained is $k$-linear, not
merely $k^{\mathrm{perf}}$-linear.

When the germ is a line, $X=\alpha z$ with $\alpha_1,\dots,\alpha_n\in C$
linearly independent over $k$, Theorem~B says that $z,e_C(\alpha_1z),\dots,
e_C(\alpha_nz)$ are algebraically independent over $C$.  For
$\alpha_1,\dots,\alpha_n$ in an algebraic closure of $\ki$, linearly
independent over $k$, the algebraic independence of these functions over $k$
is a theorem of Yu \cite{Yu89}, and Denis extended it to the
$\theta$-derivatives $e_C^{(m)}(\alpha_iz)$, $m\le p-1$ \cite{Den93}; both
results are recalled in \cite[p.~76]{Den95}.  As recalled there, the proof
in \cite{Den93} uses that these functions are additive in $z$, so that, by a
theorem of
Artin, only additive polynomials give algebraic relations among them.
Theorem~B is the Ax form for arbitrary germs, where the coordinates need not
be additive in the parameters.
For Drinfeld modules, Binyamini, Novikov and Saettone prove an analogue of the
Ax--Lindemann theorem for a product of two Drinfeld modules of equal rank
\cite[Theorem~B, case~(D), and Theorem~3.1]{BNS26a} and, in odd characteristic,
the Ax--Schanuel theorem for the Drinfeld $j$-function
\cite[Theorem~A and Remark~1.1]{BNS26b}.
After Version~1 of this paper (December~16, 2026) appeared, A.~Todorov
posted a preprint \cite{Tod26} on December~22, 2026, whose Theorem~1
states the inequality of Theorem~B in the case without the further
coordinates~$Z$, and whose Theorem~2 states a version for the Carlitz
exponentials of the fields $\mathbb F_{q^r}(\theta)$ for several $r\ge1$,
together with their hyperderivatives in~$\theta$.

\emph{Kummer theory.}  The back-and-forth system has to match infinite
systems of division points.  The changes of a logarithm form the countable
group $\pit A$, while the coherent systems of division points of a given
point form a torsor under the uncountable Tate module; so one must show that a
finite level of division points determines the rest.  Over the algebraically
closed fields of constants that occur here, this is the following openness
theorem.  For a field $L$ we write $\AS(L)=\{h^p-h:h\in L\}$, and
$T_C=\varprojlim_{a\ne0}C[a]$ for the Tate module of the Carlitz module, the
limit over $A\smallsetminus\{0\}$ ordered by divisibility with transition maps
$C_b\colon C[ab]\to C[a]$.

\begin{theoremC}[\Cref{thm:kummer}]
Let $B$ be an algebraically closed field containing $k$, let $L$ be a finitely
generated field extension of $B$, and let $y\in L^n$ be such that $C_a(y)\notin
B$ for every nonzero $a\in A^n$.  Then the image of $\Gal(L^{\mathrm{sep}}/L)$
in $T_C^n$ under the Kummer map of a coherent system of division points of $y$
is open.
\end{theoremC}

The proof dualizes the Kummer map by the Artin--Schreier pairing between the
torsion of the Carlitz module and the torsion of its adjoint, the
$\Fp$-valued pairing found independently by Elkies and Poonen \cite{Poo96},
whose $A$-module form \cite[Corollary~11]{Poo96} was found independently by
Taguchi \cite{Tag95};
it then uses a computation of the centralizer of $C_\theta$ in the skew field
of fractions of the ring of additive polynomials, together with
Artin--Schreier theory on a curve.  The Carlitz--Hayes theorem on the Galois
action on Carlitz torsion \cite{Hay74} is the only arithmetic input.

Theorem~C is the analogue for the Carlitz module, over an algebraically closed
field of constants, of the Kummer-theoretic step in the argument of Bays and
Kirby \cite[Proposition~3.24]{BK18}, which they use in the proof of
\cite[Proposition~3.22]{BK18} to match finitely many levels of division
points.  In characteristic zero this step rests on work of Bertrand and of
Bays, Gavrilovich and Hils \cite[Section~3]{BGH14} (see \cite{BK18} for the
references), and, for covers of the multiplicative group, on Zilber's Kummer
theory \cite{Zil06}.
Kummer theory for Drinfeld modules has been developed over finite extensions of
$k$ for modules of rank one by Chi and Li \cite{CL99} and for singular modules
by Li \cite[Main Theorem~1]{Li01}, and over arbitrary fields finitely generated
over $\Fp$ by Pink \cite[Theorem~1.6]{Pin16}; we are not aware of a statement
over an algebraically closed base, and our proof does not use these results.

\emph{Genericity.}  In characteristic zero, closedness is used to produce
solutions that are generic over a given countable field.  For $e_C$ this is
false as stated: the equation $e_C(z)=z$ has countably many solutions, all
of which lie in a suitable countable field \cite[Example~2.2]{Bak26}.  We
prove a genericity theorem only for the moving loci that occur as extensions
of a strong finitely generated domain over a countable analytically closed
base (\Cref{thm:moving}).  The anomalous-intersection control that it needs
is supplied by Theorem~B applied to the generic member of a finite-dimensional
algebraic family of formal intersection germs.

\subsection{Organization}
\Cref{sec:prelim} fixes notation, defines exponential-algebraic closedness
and proves that it implies density of graph points on free rotund varieties.
\Cref{sec:Ax} proves Theorem~B, \Cref{sec:base} constructs the countable
bases and the relative predimension, \Cref{sec:kummer} proves Theorem~C,
\Cref{sec:moving} proves the genericity theorem, and \Cref{sec:bf} constructs
the back-and-forth system and proves Theorem~A.

Version~2 writes out the division of power series used in
\Cref{sec:Ax,sec:moving}, the passage from the Chebotarev density theorem to
the form~\ref{C3} used in \Cref{sec:Ax}, the finite-dimensionality of the
space $L(\Delta_0)$ in the proof of \Cref{thm:kummer}, the case $n=0$ of
\Cref{thm:Ax}, and short proofs of several standard facts used in the text.
It states \Cref{lem:pairing}(d) also for the elements of
$\Gal(k^{\mathrm{sep}}/k)$, to which it is applied, gives exact references
for several cited results, and describes the settings of \cite{CL99},
\cite{Li01} and \cite{Pin16} more precisely, and cites a later preprint of Todorov \cite{Tod26}.  No theorem changes.

\section{Exponential-algebraic closedness and density}
\label{sec:prelim}

\subsection{Notation}
Throughout, $q=p^{\kappa}$, $A=\Fq[\theta]$, $k=\Fq(\theta)$, and $\Ci$ is as
in \Cref{sec:intro}; we write $e=e_C$.  For $a\in A$, $C_a$ is the
$\Fq$-linear polynomial determined by $C_\theta(Y)=\theta Y+Y^q$ and
$C_{ab}=C_a\circ C_b$; it has degree $q^{\deg a}$, its leading coefficient is
the leading coefficient of $a$, and its coefficient of $Y$ is $a$.  For $a\ne0$
we write $C[a]\subseteq\Ci$ for the set of roots of $C_a$, an $A$-module free of
rank one over $A/a$ \cite[\S2.2]{BP20}.  A field is \emph{finitely generated} if it is finitely
generated over $k$.  For a subfield $F\subseteq\Ci$ we write $F^{\mathrm{alg}}$
for the relative algebraic closure of $F$ in $\Ci$.

We use the following classical facts \cite{Car35,Gos96,Tha04,Hay74,Ros02};
see \cite[\S2.2]{BP20} for (C1) and for the Galois statement in (C2).
\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item\label{C1} $e$ is entire, $\Fq$-linear and surjective onto $\Ci$,
  $e(az)=C_a(e(z))$ for $a\in A$, and $\ker e=\pit A$ for some $\pit\in\Ci$.
  As a formal power series, $e\in k[[z]]$ is additive.
\item\label{C2} For $a\ne0$, $C_a$ is separable, $C[a]\subseteq k^{\mathrm{sep}}$,
  and the action of $\Gal(k^{\mathrm{sep}}/k)$ on $T_C=\varprojlim C[a]$
  is through a surjection $\chi\colon\Gal(k^{\mathrm{sep}}/k)\to\Ahat^\times$,
  $g(\xi)=\chi(g)\xi$, where $\Ahat=\varprojlim A/a$.
  \textup{(}For each $a\ne0$, $\Gal(k(C[a])/k)\cong(A/a)^\times$, $g\mapsto u$
  with $g(\xi)=C_u(\xi)$ on $C[a]$ \cite[\S2.2]{BP20}; these maps are compatible,
  so their limit $\chi$ is continuous with dense image, and it is surjective
  since its image is compact.\textup{)}
\end{enumerate}
For an algebraically closed field $B$ containing $k$ we use the same notation
in $B$: $C[a]$ is the set of roots of $C_a$ in $B$, and $T_C=\varprojlim C[a]$
is formed in $B$; for $B\subseteq\Ci$ these are the objects above, and
\Cref{sec:kummer} uses them in this sense.
For a row $a\in A^n$ and $x,y$ in a field containing $k$ we use the notation
$a\cdot x$, $C_a(y)$ and $[M](x,y)$ of \Cref{sec:intro}.  Then
$e(Mz)=C_M(e(z))$ for $z\in\Ci^n$.  For a field $F\subseteq\Ci$ and a tuple
$w$ we write $\Loc_F(w)$ for the set of common zeros in $\Ci$ of the
polynomials over $F$ that vanish at $w$, and call it the \emph{locus} of $w$
over $F$.

\subsection{Data and varieties}
\begin{definition}\label{def:datum}
Let $K_0$ be a finitely generated field with $k\subseteq K_0\subseteq\Ci$,
and let $x,y\in\Ci^n$, $n\ge0$.
\begin{enumerate}[label=(\roman*)]
\item $(x,y)$ is \emph{generic} over $K_0$ if $\trdeg_{K_0}K_0(x,y)=n$.
\item $(x,y)$ is \emph{free} over $K_0$ if for every nonzero $a\in A^n$
  neither $a\cdot x$ nor $C_a(y)$ is algebraic over $K_0$.
\item $(x,y)$ is \emph{rotund} over $K_0$ if
  $\rk_kM\le\trdeg_{K_0}K_0(Mx,C_My)$ for every $n\times n$ matrix $M$ over
  $A$.
\item $(z,w)\in\Ci^n\times\Ci^n$ lies on the \emph{locus} of $(x,y)$ over
  $K_0$ if every polynomial over $K_0$ vanishing at $(x,y)$ vanishes at
  $(z,w)$.
\end{enumerate}
We say that $(\Ci,e)$ is \emph{exponentially-algebraically closed} if for
every such $K_0$ and $n$ and every generic, free and rotund datum $(x,y)$ over
$K_0$ there is $z\in\Ci^n$ with $(z,e(z))$ on the locus of $(x,y)$ over
$K_0$.  We say that it satisfies the \emph{dense form} if moreover, for every
polynomial $f$ over $K_0$ in $2n$ variables with $f(x,y)\ne0$, such a $z$
can be chosen with $f(z,e(z))\ne0$.
\end{definition}

\begin{definition}\label{def:geom}
Let $V\subseteq\Ci^n\times\Ci^n$ be an irreducible Zariski-closed set, with
coordinates $(X,Y)$.
\begin{enumerate}[label=(\roman*)]
\item $V$ has \emph{critical dimension} if $\dim V=n$.
\item $V$ is \emph{free} if for every nonzero $a\in A^n$ neither $a\cdot X$
  nor $C_a(Y)$ is constant on $V$.
\item $V$ is \emph{rotund} if $\dim\overline{[M](V)}\ge\rk_kM$ for every
  $n\times n$ matrix $M$ over $A$.
\item A \emph{graph point} of $V$ is a point $(z,e(z))\in V$, $z\in\Ci^n$.
\end{enumerate}
\end{definition}

These are the definitions of \cite[Definitions~2.1 and~13.1]{Bak26}.

\subsection{The dense form}
The following is \cite[Theorem~13.2]{Bak26}; we include its proof, which is
short, because Theorem~A depends on it.  The proof uses no property of $e$
other than the hypothesis.

\begin{proposition}\label{prop:dense}
If $(\Ci,e)$ is exponentially-algebraically closed, then it satisfies the
dense form.
\end{proposition}

\begin{proof}
Fix $K_0$, $n$, a generic, free and rotund datum $(x,y)$ over $K_0$ and a
polynomial $f$ over $K_0$ with $g\defeq f(x,y)\ne0$.  Let
$L_0=K_0(x,y)$ and $L=K_0^{\mathrm{alg}}$; then $L$ is a field containing $k$,
hence a $k$-subspace of $\Ci$.

\emph{Case A: $g$ is algebraic over $K_0$.}  Exponential-algebraic closedness
gives $z$ with $(z,e(z))$ on the locus of $(x,y)$ over $K_0$.  Let $\mu$ be the
minimal polynomial of $g$ over $K_0$; since $\mu$ is irreducible and $g\ne0$,
$\mu(0)\ne0$ (this holds whether or not $\mu$ is separable).  The polynomial
$\mu(f)$ has coefficients in $K_0$ and vanishes at $(x,y)$, hence at
$(z,e(z))$; so $\mu(f(z,e(z)))=0$ and $f(z,e(z))\ne0$.

\emph{Case B: $g$ is transcendental over $K_0$.}  Let $W=\sum_ikx_i$.  There
is $N$ with $1\le N\le n+1$ and $g^{-N}\notin L+W$.  Otherwise the images of
$g^{-1},\dots,g^{-(n+1)}$ in the $k$-vector space $(L+W)/L$, which has
dimension at most $n$, would satisfy a nontrivial relation
$\sum_Nc_Ng^{-N}=\ell\in L$ with $c_N\in k$; multiplying by $g^{n+1}$ gives a
nonzero polynomial over $L$ vanishing at $g$, so $g$ would be algebraic over
$L$, hence over $K_0$.  The field $k$ is countable, so $K_0$ and $L_0$ are
countable, while $\Ci$ is uncountable; choose $w\in\Ci$ transcendental over
$L_0$.  Put $u=g^{-N}$, $x'=(x,u)$ and $y'=(y,w)$.

\emph{Genericity.}  $K_0(x',y')=L_0(w)$, so $\trdeg_{K_0}K_0(x',y')=n+1$.

\emph{Freeness.}  Let $0\ne a'=(a,b)\in A^{n+1}$ with $a\in A^n$, $b\in A$.
If $b=0$, freeness of $(x,y)$ applies.  If $b\ne0$, then
$C_{a'}(y')=C_a(y)+C_b(w)$ is the value at $w$ of a polynomial over $L_0$ of
degree $q^{\deg b}\ge1$, so it is transcendental over $L_0\supseteq K_0$; and
if $a\cdot x+bu$ were algebraic over $K_0$, it would lie in $L$, and then
$u=b^{-1}(a\cdot x+bu)-b^{-1}a\cdot x\in L+W$, which is false.

\emph{Rotundity.}  Let $M'=[M\mid c]$ be an $(n+1)\times(n+1)$ matrix over $A$
with last column $c$, of rank $r$ over $k$.  Write $\sigma_i=M_i\cdot x$ and
$\tau_i=C_{M_i}(y)$ for the rows $M_i$ of $M$, so that the entries of
$[M'](x',y')$ are $s_i=\sigma_i+c_iu$ and $t_i=\tau_i+C_{c_i}(w)$, and let
$E=K_0(s,t)$.  If $c=0$, the $n+1$ rows of $M$ in $k^n$ are linearly
dependent; deleting a row that lies in the span of the others leaves an
$n\times n$ matrix $N_0$ of rank $r$ whose entries of $[N_0](x,y)$ are among
the $s_i,t_i$, and rotundity of $(x,y)$ gives $r\le\trdeg_{K_0}E$.  If
$c\ne0$, choose $i_0$ with $c_{i_0}\ne0$ and let $N$ be the $n\times n$ matrix
with rows $c_{i_0}M_i-c_iM_{i_0}$, $i\ne i_0$.  The entries of $[N](x,y)$ are
$c_{i_0}s_i-c_is_{i_0}$ and $C_{c_{i_0}}(t_i)-C_{c_i}(t_{i_0})$, because the
terms in $u$ cancel and the terms in $w$ cancel, since
$C_{c_{i_0}}C_{c_i}=C_{c_i}C_{c_{i_0}}$; so they lie in $E\cap L_0$.  Each row
$(M_i,c_i)$, $i\ne i_0$, is a $k$-linear combination of
$(c_{i_0}M_i-c_iM_{i_0},0)$ and $(M_{i_0},c_{i_0})$, so $r\le\rk_kN+1$.
Rotundity of $(x,y)$ gives $\rk_kN\le\trdeg_{K_0}F''$ for the field $F''$
generated over $K_0$ by the entries of $[N](x,y)$.  The element
$t_{i_0}=\tau_{i_0}+C_{c_{i_0}}(w)\in E$ is transcendental over
$L_0\supseteq F''$, so $\trdeg_{K_0}E\ge\trdeg_{K_0}F''+1\ge r$.

\emph{Conclusion.}  Exponential-algebraic closedness gives
$z'\in\Ci^{n+1}$ with $(z',e(z'))$ on the locus of $(x',y')$ over $K_0$.  Let
$z$ consist of the first $n$ coordinates of $z'$.  Polynomials in $(x,y)$
alone show that $(z,e(z))$ is on the locus of $(x,y)$, and the polynomial
$X_{n+1}f^N-1$ vanishes at $(x',y')$, so $z'_{n+1}f(z,e(z))^N=1$ and
$f(z,e(z))\ne0$.
\end{proof}

\subsection{From data to varieties}
The genericity theorem of \Cref{sec:moving} uses exponential-algebraic
closedness for varieties defined over fields that need not be finitely
generated.  The next lemma makes the passage.  The point that needs care is
that a finitely generated field $K_0$ is imperfect, so the equations of a
variety need not define a geometrically reduced scheme over $K_0$.

\begin{lemma}\label{lem:translate}
Let $V\subseteq\Ci^{2n}$ be an irreducible Zariski-closed set of dimension
$n$, and let $W\subsetneq V$ be Zariski-closed.  Let $K_0$ be a finitely
generated field with $k\subseteq K_0\subseteq\Ci$ containing the coefficients
of finitely many polynomials whose common zero set is $V$ and of finitely
many polynomials whose common zero set is $W$.  Then:
\begin{enumerate}[label=(\roman*)]
\item there is $(x,y)\in V$ with $\trdeg_{K_0}K_0(x,y)=n$, and for every such
  point $\Loc_{K_0}(x,y)=V$;
\item for such a point and $a\in A^n$, $a\cdot x$ is algebraic over $K_0$ if
  and only if $a\cdot X$ is constant on $V$, and $C_a(y)$ is algebraic over
  $K_0$ if and only if $C_a(Y)$ is constant on $V$;
\item for such a point and every $n\times n$ matrix $M$ over $A$,
  $\trdeg_{K_0}K_0(Mx,C_My)=\dim\overline{[M](V)}$;
\item for such a point, some polynomial $f$ over $K_0$ among the chosen
  equations of $W$ satisfies $f(x,y)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $J\subseteq K_0[X,Y]$ be the ideal generated by the chosen equations
of $V$, and $P$ its radical.  If $f,g\in K_0[X,Y]$ and $fg\in P$, then
$V\subseteq\{f=0\}\cup\{g=0\}$, so $f$ or $g$ vanishes on the irreducible $V$;
by the Nullstellensatz over $\Ci$ some power of it lies in $J\Ci[X,Y]\cap
K_0[X,Y]=J$.  So $P$ is prime.  The Krull dimension of a finitely generated
algebra does not change under extension of the base field, so
$\trdeg_{K_0}\operatorname{Frac}(K_0[X,Y]/P)=\dim V=n$.  The field $\Ci$ is
algebraically closed and has uncountable transcendence degree over the
countable field $K_0$, so $\operatorname{Frac}(K_0[X,Y]/P)$ embeds in $\Ci$
over $K_0$; the images of $X,Y$ form a point $(x,y)$ of the zero set of $P$,
which is $V$, with $\trdeg_{K_0}K_0(x,y)=n$.  For any $(x,y)\in V$ with this
transcendence degree, the prime ideal of polynomials over $K_0$ vanishing at
$(x,y)$ contains $P$, and both have quotients of dimension $n$; so they are
equal, and $\Loc_{K_0}(x,y)=V$.

(ii) Suppose that $a\cdot X$ takes the constant value $c$ on $V$.  The set
$\{c\}$ is the image of $V$ under a polynomial map with coefficients in $A$,
so by Chevalley's theorem on constructible sets (quantifier elimination for
algebraically closed fields) it is definable over $K_0$ in the field $\Ci$;
a finite definable set consists of elements algebraic over the parameters
\cite[Section~3.2]{Mar02}, so $c=a\cdot x$ is algebraic over $K_0$.
Conversely, if $\mu(a\cdot x)=0$ for the minimal polynomial $\mu$ of $a\cdot
x$ over $K_0$, then $\mu(a\cdot X)$ is a polynomial over $K_0$ vanishing at
$(x,y)$, so it vanishes on $\Loc_{K_0}(x,y)=V$; thus $a\cdot X$ takes finitely
many values on the irreducible set $V$, hence one value.  The same argument
applies to $C_a(Y)$, whose coefficients lie in $A\subseteq K_0$.

(iii) A polynomial $G$ over $K_0$ vanishing at $[M](x,y)$ pulls back under the
polynomial map $[M]$, whose coefficients lie in $A$, to a polynomial over $K_0$
vanishing at $(x,y)$; so $G$ vanishes on $[M](V)$ and on its closure
$V_M\defeq\overline{[M](V)}$.  Hence $V_M\subseteq\Loc_{K_0}([M](x,y))$.
Conversely, $[M](V)$ is definable over $K_0$, so $V_M$ is a Zariski-closed
set definable over $K_0$, and its ideal is stable under the automorphisms of
the field $\Ci$ over $K_0$.  The reduced Gr\"obner basis of this ideal (for a
fixed monomial ordering) is therefore fixed by these automorphisms, whose
common fixed field is the perfect closure of $K_0$, since $\Ci$ is
algebraically closed
(an element $c\notin K_0^{\mathrm{alg}}$ is moved by an automorphism extending
$c\mapsto c+1$ on $K_0(c)$, and an element of $K_0^{\mathrm{alg}}$ that is not
purely inseparable over $K_0$ has a distinct $K_0$-conjugate $c'$, and
$c\mapsto c'$ extends to an automorphism of $K_0^{\mathrm{alg}}$ over $K_0$; in
both cases this automorphism of a subfield extends to $\Ci$, because $\Ci$ is
algebraically closed: extend by the identity on a transcendence basis, then to
the algebraic closure, the extension being onto because its image is
algebraically closed and $\Ci$ is algebraic over it).  So $V_M$ is the zero set of
finitely many polynomials $G_1,\dots,G_s$ with coefficients in the perfect
closure of $K_0$;
for a suitable $p$-power $p^m$ the polynomials $G_i^{p^m}$ have coefficients
in $K_0$, the same zero set, and vanish at $[M](x,y)\in V_M$.  So
$\Loc_{K_0}([M](x,y))\subseteq V_M$.  Hence $V_M=\Loc_{K_0}([M](x,y))$, whose
dimension is $\trdeg_{K_0}K_0(Mx,C_My)$.

(iv) Since $W\ne V$, some chosen equation $f$ of $W$ does not vanish
identically on $V$; if $f(x,y)=0$, then $f$ would vanish on
$\Loc_{K_0}(x,y)=V$.
\end{proof}

\begin{corollary}\label{cor:density}
Suppose that $(\Ci,e)$ is exponentially-algebraically closed.  Let
$V\subseteq\Ci^{2n}$ be an irreducible Zariski-closed set of critical
dimension which is free and rotund, and let $W\subsetneq V$ be
Zariski-closed.  Then $V$ has a graph point outside $W$.  In particular the
graph points of $V$ are Zariski dense in $V$.
\end{corollary}

\begin{proof}
Choose $K_0$ as in \Cref{lem:translate}, which is possible because $V$ and
$W$ are each the zero set of finitely many polynomials, and a point $(x,y)$ and
a polynomial $f$ as in~(i) and~(iv) there.  By~(i), $(x,y)$ is generic over
$K_0$; by~(ii) and freeness of $V$ it is free over $K_0$; by~(iii) and
rotundity of $V$ it is rotund over $K_0$.  By \Cref{prop:dense} there is $z$
with $(z,e(z))\in\Loc_{K_0}(x,y)=V$ and $f(z,e(z))\ne0$, so that
$(z,e(z))\notin W$.
\end{proof}

\subsection{Quasiminimality}
\begin{definition}\label{def:qm}
The structure $(\Ci;+,\cdot,e)$ is \emph{quasiminimal} if every subset of
$\Ci$ that is definable, with parameters from $\Ci$, by a first-order formula
in the language $\{+,-,\cdot,0,1,e\}$, with $e$ a unary function symbol, is
countable or co-countable.
\end{definition}

The graph $\Gamma_e=\{(z,e(z))\}$ and the function $e$ define each other, so
the definable sets are the same in the relational language
$\{+,-,\cdot,0,1,\Gamma_e\}$; we work in the latter in \Cref{sec:bf}.

\section{A functional inequality for the Carlitz exponential}
\label{sec:Ax}

\subsection{Statement}
Let $C$ be an algebraically closed field containing $k$; no valuation on $C$
is assumed.  We regard $e(Z)=\sum_{j\ge0}Z^{q^j}/D_j$ as a formal power series
with coefficients in $k\subseteq C$.  An \emph{irreducible formal germ} at the
origin of $C^{m}$ is given by a prime ideal $\mathfrak q$ of $C[[w]]$,
$w=(w_1,\dots,w_m)$; its dimension is $\dim C[[w]]/\mathfrak q$, a series
\emph{vanishes on} it if it lies in $\mathfrak q$, and its \emph{Zariski
closure} $\Zcl(\mathcal W)$ is the zero set in $C^m$ of
$\mathfrak q\cap C[w]$.

\begin{theorem}\label{thm:Ax}
Let $C$ be an algebraically closed field containing $k$, and let $\mathcal W$
be an irreducible formal germ at the origin of affine space over $C$ with
coordinates $(X,Y,Z)$, where $X=(X_1,\dots,X_n)$, $Y=(Y_1,\dots,Y_n)$ and $Z$
is a further finite list of coordinates.  Suppose that $Y_i-e(X_i)$ vanishes
on $\mathcal W$ for every $i$, and that no nonzero $k$-linear combination of
$X_1,\dots,X_n$ vanishes on $\mathcal W$.  Then
\[
  \dim\Zcl(\mathcal W)\ \ge\ n+\dim\mathcal W.
\]
\end{theorem}

The proof occupies the rest of this section.  Write $\tau$ for the $p$-th
power map.  A one-variable additive power series $\sum_ic_iZ^{p^i}$ over $C$
is identified with $\sum_ic_i\tau^i$ in the skew power series ring $C[[\tau]]$,
$\tau c=c^p\tau$; composition corresponds to multiplication.  Since $C$ is
perfect, $C[[\tau]]$ embeds in the skew Laurent series field
$\Dhat=C((\tau))$, in which $\tau^{-1}c=c^{1/p}\tau^{-1}$.  An additive
power series from $C^m$ to $C^n$ is an $n\times m$ matrix over $C[[\tau]]$,
and an additive polynomial map is a matrix over the polynomial ring
$C[\tau]$.  With $q=p^\kappa$,
\[
  e=\sum_{j\ge0}D_j^{-1}\tau^{\kappa j}\in k[[\tau]].
\]

\medskip\noindent\emph{Division of power series.}
Let $K$ be a field and $Z=(Z_1,\dots,Z_\ell)$ (any finite list of variables; it
is not the $Z$ of \Cref{thm:Ax}).  A \emph{local degree ordering}
of the monomials in $Z$ is a total order in which a monomial of lower total
degree comes first, ties being broken by a fixed monomial ordering; it is
compatible with multiplication by monomials, and each degree contains only
finitely many monomials, so every strictly increasing sequence of monomials
has degrees tending to infinity.  The \emph{leading monomial} $\LM(f)$ of a
nonzero $f\in K[[Z]]$ is the first monomial of its support, so that
$\deg\LM(f)=\operatorname{ord}f$, and its coefficient is the \emph{leading
coefficient}.  For an ideal $I$ the set $\LM(I)$ of leading monomials of its
nonzero elements is a monomial ideal, since $\LM(Z^\gamma f)=Z^\gamma\LM(f)$;
a monomial not in $\LM(I)$ is \emph{standard}.  A \emph{standard basis} of
$I$ is a finite family $G_1,\dots,G_{j_0}$ of elements of $I$ whose leading
monomials generate $\LM(I)$; one exists, since a monomial ideal is finitely
generated (Dickson's lemma), and we may normalize the leading coefficients
to $1$.

\emph{Division.}  Let $G_1,\dots,G_{j_0}\in K[[Z]]$ have leading coefficient
$1$, and let $f\in K[[Z]]$ have order $o$.  Put $f^{(0)}=f$.  If
$f^{(s)}\ne0$, let $c_sm_s$ be its leading term.  If $m_s$ is divisible by
some $\LM(G_j)$, take the least such $j$ and put
$f^{(s+1)}=f^{(s)}-c_s(m_s/\LM(G_j))G_j$, recording the term
$c_sm_s/\LM(G_j)$ for $Q_j$; otherwise put $f^{(s+1)}=f^{(s)}-c_sm_s$,
recording $c_sm_s$ for $r$.  Since $(m_s/\LM(G_j))G_j$ has leading term
$m_s$ with coefficient $1$, every monomial in the support of $f^{(s+1)}$ comes
after $m_s$; so $m_0<m_1<\cdots$, the monomials $m_s$ are distinct, and
$\deg m_s\to\infty$ unless some $f^{(s)}$ vanishes, in which case the process
stops.  Let $Q_j$ and $r$ be the formal sums of the recorded terms; each
monomial occurs in at most one recorded term of $Q_j$ (namely
$m_s/\LM(G_j)$ for a single $s$) and in at most one of $r$, so these are
well-defined power series.
Since multiplication in $K[[Z]]$ is continuous for the $(Z)$-adic topology and
the orders $\deg m_s$ of the subtracted terms tend to infinity,
$\sum_jQ_jG_j+r$ is the sum of all the subtracted terms.  For every $s_0$,
\[
  f-\sum_jQ_jG_j-r=f^{(s_0)}-\sum_{s\ge s_0}(\text{the term subtracted at step }s),
\]
and every series on the right has order at least $\deg m_{s_0}$; letting $s_0$
grow, $f=\sum_jQ_jG_j+r$.  This division has the following properties.
\begin{enumerate}[label=(Div\arabic*),leftmargin=*]
\item\label{Div1} \emph{Ring operations.}  Let $R_0\subseteq K$ be the subring
  generated by the coefficients of $f$ and of the $G_j$.  By induction on $s$
  every coefficient of $f^{(s)}$ lies in $R_0$: a coefficient of $f^{(s+1)}$ is
  a coefficient of $f^{(s)}$ minus $c_s$ times a coefficient of $G_j$, and no
  division occurs because the leading coefficients are $1$.  Every
  coefficient of $Q_j$ and of $r$ is one of the $c_s$, so lies in $R_0$; and a
  given coefficient is fixed after the finitely many steps with
  $\deg m_s\le\deg(\text{that monomial})+\max_j\operatorname{ord}G_j$.
\item\label{Div2} \emph{Order.}  Since $m_s$ comes after $m_0=\LM(f)$, $\deg
  m_s\ge o$, and $\deg\LM(G_j)=\operatorname{ord}G_j$; so every monomial of
  $Q_j$ has degree at least $o-\operatorname{ord}G_j\ge
  o-\max_j\operatorname{ord}G_j$.
\item\label{Div3} \emph{Remainder.}  No monomial of $r$ is divisible by any
  $\LM(G_j)$.  If $G_1,\dots,G_{j_0}$ is a standard basis of an ideal $I$, the
  monomials of $r$ are therefore standard; if moreover $f\in I$, then
  $r=f-\sum_jQ_jG_j\in I$, and $r\ne0$ would give $\LM(r)\in\LM(I)$, which is
  impossible; so $r=0$.  In particular a standard basis of $I$ generates $I$.
\end{enumerate}
Nothing here depends on the characteristic of $K$.  (For the division
theorem in general see \cite[Chapter~6]{GP08}; only \ref{Div1}--\ref{Div3},
proved above, are used.)

\subsection{The formal intersection lemma}
The following lemma is, in substance, the case of vector groups of
Kowalski's positive-characteristic Ax theorem
\cite[Theorem~1.11(2), Theorem~3.7 and Proposition~4.5]{Kow19}, which is the
positive-characteristic form of Ax's theorem on analytic subgroups of
algebraic groups \cite{Ax72}.  We give a proof in the form used below.

\begin{lemma}\label{lem:formal}
Let $C$ be an algebraically closed field containing $k$, let
$\mathcal W$ be an irreducible formal germ at the origin of $C^m$, let
$V=\Zcl(\mathcal W)$, and let $H\subseteq C^m$ be the algebraic subgroup of
$\Ga^m$ generated by $V$.  Let $F=(F_1,\dots,F_n)$ be additive power series in
$w=(w_1,\dots,w_m)$ with coefficients in $C$ that vanish on $\mathcal W$.  If
$\dim V<n+\dim\mathcal W$, then there are one-variable additive power series
$L_1,\dots,L_n$ over $C$, not all zero, such that $\sum_iL_i(F_i)$ lies in
the ideal of $C[[w]]$ generated by the polynomials vanishing on $H$.
\end{lemma}

\begin{proof}
Let $m_1=\dim V$ and $h=\dim\mathcal W$.  Note that $0\in V$.

\emph{Step 1: Taylor maps on $V$.}  Let $K_1=C(V)$, let $v\in K_1^m$ be the
generic point (the coordinate functions), and let $s=(s_1,\dots,s_{m_1})$ be a
separating transcendence basis of $K_1$ over the perfect field $C$.  Let
$U=(U_1,\dots,U_{m_1})$.  There is a unique ring homomorphism
$\Delta_U\colon K_1\to K_1[[U]]$ that is the identity on $C$, sends $s_i$ to
$s_i+U_i$, and reduces to the identity modulo $(U)$: on $C(s)$ it is
substitution, and it extends uniquely through the finite separable extension
$K_1/C(s)$ by Hensel's lemma.  By uniqueness, $\Delta_U\circ\Delta_{U'}=
\Delta_{U+U'}$, where on the left $\Delta_U$ is applied to the coefficients of
a series in $U'$.  Put
\[
  f(U)\defeq F(\Delta_Uv-v)\in K_1[[U]]^n .
\]
Since $F$ is additive with coefficients in $C$, and
$\Delta_{U+U'}v-v=\Delta_U(\Delta_{U'}v-v)+(\Delta_Uv-v)$,
\begin{equation}\label{eq:cocycle}
  f(U+U')=f(U)+\Delta_U\bigl(f(U')\bigr).
\end{equation}

\emph{Step 2: a Taylor map on $\mathcal W$.}  Let $\mathfrak q\subseteq C[[w]]$
be the prime ideal of $\mathcal W$, $R_{\mathcal W}=C[[w]]/\mathfrak q$ and
$L_1=\operatorname{Frac}(R_{\mathcal W})$.  The ring
$C[V]=C[w]/(\mathfrak q\cap C[w])$ embeds in $R_{\mathcal W}$, so $K_1\subseteq
L_1$, and $v$ is the image of $w$.  By Noether normalization
\cite[Tag~032D]{Stacks} $R_{\mathcal W}$
is finite over a power series ring $C[[t_1,\dots,t_h]]$, whose fraction field
$N_0$ has $[N_0:N_0^p]=p^h$ because $C$ is perfect; hence $[L_1:L_1^p]=p^h$.
Since $C[[w]]$ is generated as a module over $C[[w]]^p=C[[w^p]]$ by the
monomials $w^\beta$ with $0\le\beta_i<p$, we have $L_1=L_1^p(v_1,\dots,v_m)$,
and a $p$-basis $b=(b_1,\dots,b_h)$ of $L_1$ can be chosen among the
coordinates of $v$.  For each $a\ge1$ the monomials $b^\beta$,
$0\le\beta_i<p^a$, form a basis of $L_1$ over $L_1^{p^a}$, and
$\sum_\beta c_\beta^{p^a}b^\beta\mapsto\sum_\beta c_\beta^{p^a}(b+T)^\beta$ is
a ring homomorphism $L_1\to L_1[T]/(T_1^{p^a},\dots,T_h^{p^a})$, because
$(b_i+T_i)^{p^a}\equiv b_i^{p^a}$.  These homomorphisms are compatible as $a$
grows, since for $c\in L_1$ the image of $c^{p^a}$ under the next one is
congruent to $c^{p^a}$ modulo $(T_1^{p^a},\dots,T_h^{p^a})$.  In the limit we
obtain a ring homomorphism
\[
  \Theta\colon L_1\to L_1[[T]],\qquad \Theta(b_i)=b_i+T_i,\qquad
  \Theta(c)\equiv c\pmod{(T)} .
\]

\emph{The elements fixed by $\Theta$ are exactly those of $C$.}  Elements of
$C=C^{p^a}$ are fixed.  Conversely let $\Theta(c)=c$ and write
$c=\sum_\beta c_\beta^{p^a}b^\beta$.  If $c_\beta\ne0$ for some $\beta\ne0$,
take such a $\beta$ maximal for the componentwise order; then the coefficient
of $T^\beta$ in $\Theta(c)$ modulo $(T_i^{p^a})$ is $c_\beta^{p^a}\ne0$, which
is impossible.  So $c\in L_1^{p^a}$ for every $a$.  In the iterated Laurent
series field $C((t_h))\cdots((t_1))\supseteq N_0$ the support of a $p^a$-th
power lies in $p^a\mathbb Z^h$, so the elements of $N_0$ that are $p^a$-th
powers for every $a$ lie in $C$.  For $c\in L_1$ with this property put
$c_a=c^{1/p^a}\in L_1$; the fields $N_0(c_a)$ increase with $a$ and have
bounded degree, so for $a\ge a_0$ the minimal polynomials $\mu_a$ of $c_a$
over $N_0$ have a common degree, and then $\mu_a$ is obtained from
$\mu_{a+1}$ by raising its coefficients to the $p$-th power.  Hence the
coefficients of $\mu_{a_0}$ are $p^a$-th powers in $N_0$ for every $a$, so they
lie in $C$; thus $c_{a_0}$ is algebraic over $C$, hence lies in $C$, and so
does $c=c_{a_0}^{p^{a_0}}$.

\emph{The formal fibre.}  Put $\eta=\Theta(s)-s\in(T)L_1[[T]]^{m_1}$.  The
restriction of $\Theta$ to $K_1$ and the composite $\Delta_\eta$ of $\Delta_U$
with $U\mapsto\eta$ are ring homomorphisms $K_1\to L_1[[T]]$ that reduce to
the inclusion modulo $(T)$ and agree on $C(s)$; since $K_1/C(s)$ is separable
algebraic, they are equal.  Next, $f(\eta)=0$.  Indeed, for $a\ge1$ write
$F=F_{<a}+F_{\ge a}$, where $F_{<a}$ collects the terms of degree less than
$p^a$; since $F$ is additive and $C$ is perfect, $F_{\ge a}=G_a^{p^a}$ for an
additive series $G_a$.  Then modulo $(T_1^{p^a},\dots,T_h^{p^a})$,
\[
  f(\eta)=F(\Theta v-v)\equiv F_{<a}(\Theta v)-F_{<a}(v)
  =\Theta\bigl(F_{<a}(v)\bigr)-F_{<a}(v)
  =-\Theta\bigl(G_a(v)^{p^a}\bigr)+G_a(v)^{p^a}\equiv0,
\]
using $F_{<a}(v)=-F_{\ge a}(v)$ in $R_{\mathcal W}$ (as $F$ vanishes on
$\mathcal W$) and $\Theta(g^{p^a})=\Theta(g)^{p^a}\equiv g^{p^a}$.  (The series
$F(\Theta v)$ itself need not converge, which is why the difference is used.)
The $L_1$-algebra homomorphism $L_1[[U]]\to L_1[[T]]$, $U\mapsto\eta$, kills
$f$, and it is surjective, because $T_i=\Theta(b_i)-b_i=\Delta_\eta(b_i)-b_i$ is
the image of $\Delta_U(b_i)-b_i$.  Hence $\dim L_1[[U]]/(f)\ge h$.  The
Hilbert--Samuel function of $K_1[[U]]/(f)$ does not change under extension of
the coefficient field to $L_1$
(for each $j$, the $L_1$-algebra $L_1[[U]]/((f)+(U)^j)$ is
$L_1\otimes_{K_1}K_1[[U]]/((f)+(U)^j)$, as both are $L_1[U]/(U)^j$ modulo the
ideal generated by the truncations of $f$), so
\[
  h'\defeq\dim K_1[[U]]/(f)\ \ge\ h .
\]

\emph{Step 3: the formal image.}  Let $S=(S_1,\dots,S_n)$ and
\[
  I=\ker\bigl(K_1[[S]]\to K_1[[U]],\ S\mapsto f(U)\bigr).
\]
We show that $\dim K_1[[S]]/I=r\defeq m_1-h'$.  Since $K_1$ is infinite, there
are $h'$ linear forms in $U$ that form a system of parameters of
$K_1[[U]]/(f)$
(choose them one at a time: if the current quotient $R'$ has positive
dimension, the linear forms lying in a minimal prime $\mathfrak P$ of $R'$
with $\dim R'/\mathfrak P=\dim R'$ form a proper subspace, since $\mathfrak P$
is not the maximal ideal; a vector space over an infinite field is not a
finite union of proper subspaces, and a linear form outside all of them
lowers the dimension by exactly one); parametrizing their common zero set gives a $K_1$-linear
substitution $U=Bt$, $t=(t_1,\dots,t_r)$, such that $K_1[[t]]/(f(Bt))$ is
Artinian.  Let $z=(z_1,\dots,z_{m_1})$ and
\[
  R=K_1[[t,z]]/\bigl(\Delta_{Bt}f(z)\bigr),
\]
where $\Delta_{Bt}$ is applied to the coefficients of $f(z)$.  Applying
$\Delta_{Bt}$ to the coefficients from $K_1$ (and fixing $t$ and $z$) is a
ring endomorphism of $K_1[[t,z]]$ that is the identity modulo $(t)$, because
$\Delta_U$ reduces to the identity modulo $(U)$.  Since $K_1[[t,z]]$ and
$K_1[[t]]$ are complete for the $t$-adic topology, successive approximation
shows that it is an automorphism of $K_1[[t,z]]$ which maps $K_1[[t]]$ onto
itself; it carries $f(z)$ to $\Delta_{Bt}f(z)$.  Hence
$R\cong\bigl(K_1[[z]]/(f(z))\bigr)[[t]]$, so $\dim R=h'+r=m_1$ and
$K_1[[t]]\to R$ is injective.  Consider $K_1[[U]]\to R$, $U\mapsto Bt+z$.
Modulo $(Bt+z)$ the ring $R$ becomes $K_1[[t]]/(\Delta_{Bt}f(-Bt))=
K_1[[t]]/(f(Bt))$, because $\Delta_{Bt}f(-Bt)=-f(Bt)$ by \eqref{eq:cocycle};
this is Artinian, so the map is finite, and as $K_1[[U]]$ is a domain of the
same dimension $m_1$ as $R$, the map is injective.  In $R$,
$f(Bt+z)=f(Bt)+\Delta_{Bt}f(z)=f(Bt)$.  Therefore, for $g\in K_1[[S]]$,
\[
  g(f(U))=0\iff g(f(Bt+z))=0\text{ in }R\iff g(f(Bt))=0\text{ in }K_1[[t]],
\]
so $I$ is the kernel of $S\mapsto f(Bt)$, and $K_1[[t]]$ is finite over the
image.  Hence $\dim K_1[[S]]/I=r$.  If $m_1<n+h$, then $r\le m_1-h<n$ and
$I\ne0$; we assume this from now on.

\emph{Step 4: a relation over $C$.}  Let $I_{L_1}$ be the kernel of
$L_1[[S]]\to L_1[[U]]$, $S\mapsto f(U)$.  For $N\ge1$ let $I_N$ be the image
of $I$ in $K_1[[S]]/(S)^N$.  We first show that the image of $I_{L_1}$ in
$L_1[[S]]/(S)^N$ is $L_1\otimes_{K_1}I_N$.  Let $g\in I_{L_1}$ and let
$\lambda\colon L_1\to K_1$ be $K_1$-linear.  Each coefficient of $g(f(U))$ is a
finite $K_1$-linear combination of coefficients of $g$, because $f$ has no
constant term; so applying $\lambda$ to the coefficients gives
$\lambda(g)(f(U))=\lambda(g(f(U)))=0$, that is, $\lambda(g)\in I$.  Writing the
image of $g$ as $\sum_\beta\epsilon_\beta\otimes\gamma_\beta$ with
$K_1$-independent $\epsilon_\beta\in L_1$ and choosing $\lambda$ dual to the
$\epsilon_\beta$ shows that every $\gamma_\beta$ lies in $I_N$.

Next, for $g\in I$, every coefficient of $\Theta(g)$ as a series in $T$ lies
in $I_{L_1}$, where $\Theta$ is applied to the coefficients of $g$.  Indeed,
applying $\Theta$ to $g(f(U))=0$ gives $(\Theta g)(\Delta_\eta f(U))=0$, and
$\Delta_\eta f(U)=f(\eta+U)$ by \eqref{eq:cocycle} and $f(\eta)=0$; replacing
$U$ by $U-\eta$ gives $(\Theta g)(f(U))=0$.

Fix a local degree ordering of the monomials in $S$: lower total degree comes
first, ties being broken by a fixed monomial ordering.  The leading monomial
of a nonzero series is the first monomial of its support.  The leading
monomials of the nonzero elements of $I$ form a monomial ideal $\LM(I)$, and a
monomial not in $\LM(I)$ is called \emph{standard}.  The leading monomials of
elements of $I_{L_1}$ also lie in $\LM(I)$: the leading monomial of a nonzero
series is that of its image modulo $(S)^N$ for large $N$, and the pivots of a
subspace with respect to an ordered monomial basis do not change under
extension of scalars.  Hence a nonzero element of $I_{L_1}$ cannot be
supported on standard monomials.

Let $\mu$ be a minimal generator of $\LM(I)$, choose $f\in I$ with
$\LM(f)=\mu$ and leading coefficient $1$, and divide $f-\mu$ by a standard
basis of $I$ with leading coefficients $1$; by \ref{Div3},
$f-\mu=\sum_jQ_jG_j+r_\mu$ with $r_\mu$ supported on standard monomials.  Then
$g=f-\sum_jQ_jG_j=\mu+r_\mu$ lies in $I$, and its support consists of $\mu$,
with coefficient $1$, and standard monomials ($\mu\in\LM(I)$ is not
standard, so it does not occur in $r_\mu$).
For $\alpha\ne0$ the coefficient of $T^\alpha$ in $\Theta(g)$ lies in
$I_{L_1}$ and is supported on standard monomials, so it vanishes.  Hence every
coefficient of $g$ is fixed by $\Theta$, and $g\in C[[S]]$.

\emph{Step 5: the relation is additive.}  By \eqref{eq:cocycle},
$g\bigl(f(U)+\Delta_Uf(z)\bigr)=g(f(U+z))=0$ in $K_1[[U,z]]$; also
$g(f(U))=0$, and $g(\Delta_Uf(z))=\Delta_U(g(f(z)))=0$ because $g$ has
coefficients in $C$.  So the series $g(S+S')-g(S)-g(S')$ vanishes under
$S\mapsto f(U)$, $S'\mapsto\Delta_Uf(z)$.  Its monomials are mixed monomials
$S^\gamma S'^{\gamma'}$ with $\gamma,\gamma'\ne0$ and $S^{\gamma+\gamma'}$ in
the support of $g$; since every proper divisor of $\mu$ is standard and every
divisor of a standard monomial is standard, $S^\gamma$ and $S^{\gamma'}$ are
standard.  We show that the products $f(U)^\gamma(\Delta_Uf(z))^{\gamma'}$
with $\gamma,\gamma'$ standard are linearly independent over $C$, in the sense
that a convergent combination with coefficients $c_{\gamma\gamma'}\in C$ that
vanishes has all coefficients zero.  Let $\psi$ be the automorphism of
$K_1[[U,z]]$ that applies $\Delta_{-U}$ to the coefficients from $K_1$ and
fixes $U$ and $z$.  Then $\psi(\Delta_Uf(z))=f(z)$ and, by
\eqref{eq:cocycle}, $\psi(f(U))=\Delta_{-U}f(U)=-f(-U)$.  Applying $\psi$
to $\sum c_{\gamma\gamma'}f(U)^\gamma(\Delta_Uf(z))^{\gamma'}=0$ gives
\[
  \sum_{\gamma'}a_{\gamma'}(U)\,f(z)^{\gamma'}=0,\qquad
  a_{\gamma'}(U)=\sum_\gamma c_{\gamma\gamma'}\bigl(-f(-U)\bigr)^\gamma .
\]
For each monomial $U^\nu$ the coefficient of $U^\nu$ gives a series
$\sum_{\gamma'}a_{\gamma',\nu}S^{\gamma'}$ in $I$ supported on standard
monomials, so it vanishes; thus every $a_{\gamma'}=0$.  Then
$\sum_\gamma c_{\gamma\gamma'}S^\gamma$, with $S$ replaced by $-S$, lies in
the kernel of $S\mapsto f(-U)$, which is $I$ (substitute $-U$ for $U$); it is
supported on standard monomials, so it vanishes.  Hence
$g(S+S')=g(S)+g(S')$.  An additive power series over a field of
characteristic $p$ contains only monomials of the form $S_i^{p^l}$ (a monomial
involving two variables, or $S_i^c$ with $c$ not a power of $p$, contributes a
mixed monomial with nonzero coefficient, by Lucas' theorem); so
$g=\sum_iL_i(S_i)$ with one-variable additive series $L_i$ over $C$, not all
zero since $g\ne0$.

\emph{Step 6: passage to $H$.}  Put $\Phi=\sum_iL_i(F_i)$, an additive series
in $w$ with coefficients in $C$; then $\Phi(\Delta_Uv-v)=g(f(U))=0$.  The
closures of the images of the summation maps $V^N\to\Ga^m$ form an increasing
chain of irreducible closed sets containing $V$; it becomes stationary at a
closed set stable under addition, which is a subgroup since $-x=(p-1)x$; so
for some $N$ the summation map $\Sigma_N\colon V^N\to H$ is dominant
\cite[Section~7.5]{Hum75}.
Let $K_N$ be the function field of $V^N$, with generic point
$(v^{(1)},\dots,v^{(N)})$ and the Taylor map $\Delta$ in variables
$U^{(1)},\dots,U^{(N)}$ obtained as in Step~1, and let $x=\sum_jv^{(j)}$, a
generic point of $H$.  By additivity,
\[
  \Phi\Bigl(\textstyle\sum_j\bigl(\Delta v^{(j)}-v^{(j)}\bigr)\Bigr)
  =\sum_j\Phi\bigl(\Delta v^{(j)}-v^{(j)}\bigr)=0 .
\]
The map $\omega\mapsto\sum_j(\Delta v^{(j)}-v^{(j)})$ is the composite of the
homomorphism of complete local rings
$\widehat{\mathcal O}_{H_{K_N},x}\to\widehat{\mathcal O}_{V^N_{K_N},v}$
induced by $\Sigma_N$ (in coordinates centred at $x$) with the isomorphism
$\widehat{\mathcal O}_{V^N_{K_N},v}\cong K_N[[U^{(1)},\dots,U^{(N)}]]$ given by
the Taylor map at the smooth $K_N$-point $v$
(the Taylor map is surjective, since its image contains $K_N$ and the
$U^{(j)}_i=\Delta(s^{(j)}_i)-s^{(j)}_i$, where $s^{(j)}$ is the separating
transcendence basis of Step~1 for the $j$-th factor; together they form a
separating transcendence basis of $K_N$ over $C$; and both rings are
complete; both are complete regular local rings containing a field, hence
power series rings \cite[Tag~0C0S]{Stacks}, in particular domains, of the
same dimension, and a surjection between Noetherian local domains of the same
dimension is injective; so it is an isomorphism).  By generic
flatness \cite[Tag~052A]{Stacks} $\Sigma_N$
is flat over a dense open subset of $H$ defined over $C$, which contains the
generic point $x$; so the local homomorphism
$\mathcal O_{H_{K_N},x}\to\mathcal O_{V^N_{K_N},v}$ is flat.  A flat local
homomorphism of Noetherian local rings induces a flat local homomorphism of
their completions \cite[Tag~0C4G]{Stacks}; so the first homomorphism is flat
and local, hence faithfully flat \cite[Tag~00HR]{Stacks} and injective
\cite[Tag~05CK]{Stacks}.
Therefore $\Phi(\omega)$ vanishes on the formal germ of $H_{K_N}$ at $x$.  As
$H$ is a group and $x\in H(K_N)$, translation by $x$ carries this germ to the
germ at $0$, so $\Phi$ lies in the ideal of $K_N[[w]]$ generated by the
polynomials vanishing on $H$, and, by faithful flatness of $C[[w]]\to
K_N[[w]]$, in the ideal of $C[[w]]$ that they generate.
\end{proof}

\subsection{Subgroups of vector groups}
\begin{lemma}\label{lem:vector}
Let $C$ be an algebraically closed field containing $k$ and let
$H\subseteq C^N$ be a connected Zariski-closed subgroup of $\Ga^N$.  There
are matrices $P_H$ of size $N\times j$ and $P_H'$ of size $j\times N$ over
$C[\tau]$ with $P_H'P_H=I_j$ such that $H=P_H(C^j)$.
\end{lemma}

\begin{proof}
Give $H$ its reduced structure, so that it is an algebraic subgroup of
$\Ga^N$ \cite[Proposition~3.18]{MilneiAG}.  In the notation of \cite[\S15d]{MilneiAG}, $C[\tau]$ is the ring
$C_\sigma[F]$, and $C[\tau]^n=P(\Ga^n)=\operatorname{Hom}(\Ga^n,\Ga)$ by
\cite[(107), (108)]{MilneiAG} and additivity.  By \cite[Theorem~15.46]{MilneiAG}, $H\mapsto P(H)$
is a contravariant equivalence from algebraic subgroups of vector groups to
finitely generated left $C[\tau]$-modules, with quasi-inverse $U$.  The
inclusion $H\to\Ga^N$ is a monomorphism, so the restriction
$C[\tau]^N\to P(H)$ is an epimorphism of finitely generated modules, hence
surjective.  Left ideals of $C[\tau]$ are principal
\cite[Proposition~15.48]{MilneiAG}, so $C[\tau]$ is left Noetherian and the
kernel is finitely generated, by rows $g_1,\dots,g_s$, say.  As $U$ takes right exact sequences to left
exact ones \cite[p.~262]{MilneiAG}, the sequence
$0\to H\to\Ga^N\xrightarrow{G}\Ga^s$, where $G$ is the matrix with rows $g_l$,
is exact.  So $H=\{w:Gw=0\}$, with $G$ a matrix over $C[\tau]$ (see also
\cite{Hum75}).
The ring $C[\tau]$ is a left and right Euclidean domain because $C$ is
perfect \cite{Ore33}, so there are invertible matrices $E_1,E_2$ over
$C[\tau]$ with $E_1GE_2=\operatorname{diag}(d_1,\dots,d_\ell,0,\dots,0)$
and $d_i\ne0$ \cite[Chapter~3]{Jac43}.
Then $E_2^{-1}(H)=\ker(d_1)\times\dots\times\ker(d_\ell)\times C^{N-\ell}$, and
each $\ker(d_i)$ is finite.  As $H$ is connected, so is $E_2^{-1}(H)$, so
every $\ker(d_i)$ is $\{0\}$.  Take $P_H=E_2\binom{0}{I_{N-\ell}}$ and
$P_H'=(0\ \ I_{N-\ell})E_2^{-1}$, with $j=N-\ell$.
\end{proof}

\subsection{Arithmetic preliminaries}
We use three standard facts about global function fields.

\begin{enumerate}[label=(C\arabic*),leftmargin=*,start=3]
\item\label{C3} (Chebotarev.)  Let $N/k$ be a finite Galois extension and
  $\sigma\in\Gal(N/k)$.  There are $c>0$ and an infinite arithmetic
  progression $\mathcal D$ of positive integers such that, for every
  sufficiently large $d\in\mathcal D$, at least $cq^d/d$ monic irreducible
  polynomials $P_0\in A$ of degree $d$ are unramified in $N$ and have a place
  of $N$ above $P_0$ whose Frobenius element is $\sigma$
  \cite[\S1.2, display~(5)]{BSGKS20}.
\item\label{C4} (Hilbert irreducibility.)  A global function field $K$ is
  Hilbertian: for $f_1,\dots,f_r\in K[t_1,\dots,t_n,x]$ irreducible in
  $K(t)[x]$ and separable in $x$, and $0\ne g\in K[t]$, there is
  $u\in K^n$ with $g(u)\ne0$ and every $f_i(u,x)$ irreducible in
  $K[x]$ \cite[Theorem~1.10(2) and Proposition~1.11]{FJav25}; see also
  \cite{FJ08}.
\item\label{C5} (Galois descent.)  If $N/k$ is finite Galois, every
  $\Gal(N/k)$-stable $N$-subspace of $N^n$ is spanned by its intersection with
  $k^n$ \cite[Chapter~V, \S10]{Bou90}.
\end{enumerate}

For \ref{C3}, let $\mathbb F_{q^\nu}$ be the algebraic closure of $\Fq$ in $N$.
Since $\Fq$ is algebraically closed in $k$, restriction identifies
$\Gal(\mathbb F_{q^\nu}k/k)$ with $\Gal(\mathbb F_{q^\nu}/\Fq)$, which is
cyclic of order $\nu$, generated by $\operatorname{Frob}_q\colon x\mapsto x^q$;
let $d_0\in\{1,\dots,\nu\}$ be such that $\sigma$ acts on $\mathbb F_{q^\nu}$ as
$\operatorname{Frob}_q^{d_0}$, and let $\mathcal C$ be the conjugacy class of
$\sigma$ in $\Gal(N/k)$.  By the Chebotarev density theorem for function
fields \cite[\S1.2, display~(5)]{BSGKS20} (see also \cite{FJ08}), there is
$c_N>0$, depending only on $N$
and $\mathcal C$, such that, for every
sufficiently large $d\equiv d_0\pmod\nu$, the number $\pi_{\mathcal C}(d)$ of
primes of $k$ of degree $d$ that are unramified in $N$ and have Frobenius class
$\mathcal C$ satisfies
\[
  \pi_{\mathcal C}(d)\ \ge\ c_N\,\frac{q^d}{d}.
\]
Indeed, by \cite[\S1.2, display~(5)]{BSGKS20} with $E=N$ and $T=\theta$, the number
of monic irreducible $P_0\in A$ of degree $d\equiv d_0\pmod\nu$ with Frobenius
class $\mathcal C$ is $\nu\frac{|\mathcal C|}{[N:k]}\frac{q^d}{d}+O(q^{d/2}/d)$, the
implied constant depending only on $N$; as only finitely many primes ramify in
$N$, one may take $c_N=\nu|\mathcal C|/(2[N:k])$.
Take $\mathcal D=\{d\ge1:d\equiv d_0\pmod\nu\}$ and $c=c_N$.  A prime of $k$ of
degree $d\ge2$ is $(P_0)$ for a monic irreducible $P_0\in A$ of degree $d$,
since the place at infinity has degree $1$; and the Frobenius elements of the
places of $N$ above an unramified $P_0$ form one conjugacy class, so the class
is $\mathcal C$ exactly when one of them is $\sigma$.  This gives \ref{C3}.
(The progression cannot be avoided: the residue field of $(P_0)$ is
$\mathbb F_{q^d}$, so every Frobenius element above $(P_0)$ acts on
$\mathbb F_{q^\nu}$ as $\operatorname{Frob}_q^{d}$, and equals $\sigma$ only if
$d\equiv d_0\pmod\nu$.)

We also use that $\theta^{q^i}-\theta$ is the product of the monic irreducible
polynomials in $A$ whose degree divides $i$ \cite[Chapter~1]{Ros02}.
Hence, for a monic irreducible $P_0$ of degree $d$ and $\mathfrak p=(P_0)$,
the formula $D_j=\prod_{i=1}^{j}(\theta^{q^i}-\theta)^{q^{j-i}}$ gives
$v_{\mathfrak p}(D_j)=0$ for $j<d$ and $v_{\mathfrak p}(D_d)=1$.

\begin{lemma}\label{lem:specialize}
Let $F_1$ be a finitely generated field extension of $k$, let $S\subseteq F_1$
be a finitely generated $k$-subalgebra, let $\mathcal V\subseteq S$ be a
finite-dimensional $k$-subspace, and let $c_1,\dots,c_r\in S\smallsetminus\{0\}$.
There is a $k$-algebra homomorphism $\varphi\colon S\to\kbar$ that is
injective on $\mathcal V$ and satisfies $\varphi(c_i)\ne0$ for all $i$.
\end{lemma}

\begin{proof}
There is $a\ge0$ such that the compositum $F'=F_1k'$, where
$k'=k^{1/p^a}$, is separably generated over $k'$ \cite[Chapter~2]{FJ08}.
Choose a separating transcendence basis $T=(T_1,\dots,T_\ell)$ of $F'/k'$ and
a basis $\omega_1,\dots,\omega_D$ of $F'$ over $k'(T)$.  Choose a $k$-basis
$v_1,\dots,v_s$ of $\mathcal V$ and write $v_i=h^{-1}\sum_\mu
g_{i\mu}(T)\omega_\mu$ with $g_{i\mu},h\in k'[T]$, $h\ne0$.  Let $M$ be an
integer prime to $p$ that exceeds the degree in each $T_l$ of every
$g_{i\mu}$.  Then $F'$ is a finite separable extension of $k'(T^M)$, where
$T^M=(T_1^M,\dots,T_\ell^M)$, and the products $\omega_\mu T^\beta$ with
$0\le\beta_l<M$ form a basis of it.  Let $\xi$ be a primitive element of
$F'/k'(T^M)$, integral over $k'[T^M]$, with minimal polynomial $\Pi$.  For a
suitable nonzero $g_0\in k'[T^M]$, the ring
$S'=k'[T^M][g_0^{-1}][\xi]$ is free over $k'[T^M][g_0^{-1}]$ with basis the
powers of $\xi$, contains $S$, $h$, $h^{-1}$ and $c_1^{-1},\dots,c_r^{-1}$, and the
matrix expressing the $\omega_\mu T^\beta$ in the powers of $\xi$ is invertible
over $k'[T^M][g_0^{-1}]$.  The global function field $k'$ is Hilbertian
\ref{C4}, so there is $u_0\in k'^{\ell}$ with $g_0(u_0)\ne0$ such that
$\Pi(u_0,Y)$ is irreducible over $k'$.  Then $T^M\mapsto u_0$,
$\xi\mapsto$ a root of $\Pi(u_0,Y)$ in $\kbar$, defines a homomorphism
$\varphi'\colon S'\to\kbar$ whose image is a field of degree
$[F':k'(T^M)]$ over $k'$ with basis the images of the $\omega_\mu T^\beta$.
Let $\varphi=\varphi'|_S$; then $\varphi(c_i)\ne0$.  If $\sum_ia_iv_i$ with
$a_i\in k$ maps to $0$, then $h\sum_ia_iv_i=\sum_{\mu,\beta}b_{\mu\beta}\,
\omega_\mu T^\beta$ with $b_{\mu\beta}\in k'$, and applying $\varphi'$ shows
that every $b_{\mu\beta}$ vanishes; so $\sum_ia_iv_i=0$.
\end{proof}

\begin{lemma}\label{lem:count}
Let $\Psi\in\Fq[X,Y]$ be nonzero.  For $d\ge1$ let $n_\Psi(d)$ be the number
of monic irreducible $P_0\in\Fq[X]$ of degree $d$ that have a root $\alpha$
with $\Psi(\alpha,P_0'(\alpha))=0$.  Then
$n_\Psi(d)=O_\Psi\bigl(dq^{(1-1/p)d}+q^{d/p}\bigr)$; in particular
$n_\Psi(d)\,d/q^d\to0$.
\end{lemma}

\begin{proof}
For monic $P_0=X^d+\sum_{i<d}c_iX^i$ the derivative $P_0'$ depends only on
the $c_i$ with $p\nmid i$, so there are at most $q^{(1-1/p)d+1}$ possible
derivatives, and each is the derivative of at most $q^{d/p+1}$ monic
polynomials of degree $d$.  If $g\in\Fq[X]$ and $\Psi(X,g(X))\ne0$, this
polynomial has degree at most $\deg_X\Psi+d\deg_Y\Psi$, so at most that many
$\alpha$, and hence at most that many monic irreducible $P_0$ with $P_0'=g$,
are counted.  If $\Psi(X,g(X))=0$, then $Y-g$ divides $\Psi$ in $\Fq(X)[Y]$,
which happens for at most $\deg_Y\Psi$ polynomials $g$.  Summing gives
$n_\Psi(d)\le q^{(1-1/p)d+1}(\deg_X\Psi+d\deg_Y\Psi)+\deg_Y\Psi\,q^{d/p+1}$.
\end{proof}

\subsection{The matrix lemma}
\begin{lemma}\label{lem:matrix}
Let $C$ be an algebraically closed field containing $k$, let $P,Q$ be
$n\times m$ matrices over $C[\tau]$, and put $G=Q-eP$, the matrix with entries
$Q_{ij}-eP_{ij}$.  Suppose that $\rho G=0$ for some nonzero row $\rho\in
\Dhat^{\,n}$, and let $R$ be a matrix over $\Dhat$ whose columns form a basis
of the right $\Dhat$-vector space $\{c\in\Dhat^{\,m}:Gc=0\}$.  Then there is
a nonzero $a\in k^n$ with $aPR=0$.
\end{lemma}

\begin{proof}
Replacing $\rho$ by $\tau^{b_1}\rho$ and $R$ by $R\tau^{b_2}$ for suitable
$b_1,b_2\ge0$, we may assume that $\rho$ and $R$ have entries in $C[[\tau]]$.
Suppose that no nonzero $a\in k^n$ satisfies $aPR=0$.  Write
$PR=\sum_{l\ge0}X_l\tau^l$ with matrices $X_l$ over $C$.  For $a\in k^n$ we
have $aPR=\sum_l(aX_l)\tau^l$, and the subspaces
$\{a\in k^n:aX_l=0\text{ for }l\le L\}$ decrease to $0$; so there is $L_0$ such
that $a=0$ is the only $a\in k^n$ with $aX_l=0$ for all $l\le L_0$.  Write
$\rho e=\sum_{i\ge0}u_i\tau^i$ with rows $u_i\in C^n$.  Since $e$ is invertible
in $\Dhat$, $\rho e\ne0$; fix $i_0$ with $u_{i_0}\ne0$.

\emph{Step 1: specialization.}  The conclusion $aPR=0$ does not depend on
the choice of the basis $R$ (another basis is $RE$ with $E$ invertible over
$\Dhat$), and the argument uses only that $\rho$ is a nonzero row with $\rho
G=0$.  So we may take $\rho$ and $R$ to be the row and the basis produced from
$P$, $Q$ and $e$ by Gaussian elimination over the division ring $\Dhat$
(followed by the multiplication by powers of $\tau$ above), that is, by
finitely many sums, products, and inversions of nonzero elements
$\lambda\tau^{a'}(1+w)$, $\lambda\ne0$, $w\in\tau C[[\tau]]$, whose inverse
is $(1+w)^{-1}\lambda^{-p^{-a'}}\tau^{-a'}$.  Hence every coefficient of $\rho$,
$R$ and of the $u_i$ lies in $S=S_0^{1/p^{b}}$ for some $b\ge0$, where $S_0$ is
the $k$-algebra generated by the coefficients of $P$ and $Q$ and by the
inverses of the elements $\lambda^{p^b}$, for the finitely many leading
coefficients $\lambda$ that are inverted.  The ring $S$ is a finitely
generated $k$-algebra.
Apply \Cref{lem:specialize} to $S$, to the $k$-span $\mathcal V$ of the entries of
$X_0,\dots,X_{L_0}$, and to a nonzero entry of $u_{i_0}$.  The resulting
$\varphi\colon S\to\kbar$ fixes $k$ and commutes with $p$-th roots, so
applying it to all coefficients preserves the identities $\rho G=0$, $GR=0$,
$PR=\sum_lX_l\tau^l$ and $\rho e=\sum_iu_i\tau^i$; moreover $u_{i_0}$ stays
nonzero, and $a=0$ is still the only $a\in k^n$ with $aX_l=0$ for all $l\le
L_0$, because $\varphi$ is injective on $\mathcal V$.  After specialization
only these identities and properties are used; we do not need $R$ to remain
a basis of the right kernel.  We keep the notation $P,Q,\rho,R,X_l,u_i$ for the
specialized objects.  Their coefficients lie in the field generated by
$\varphi(S)$, which is a finite extension of $k$; so there are a finite
Galois extension $N/k$ and a power $P_*=p^{a_*}$ such that all of them lie in
$N^{1/P_*}$.  The specialized elimination is the same finite sequence of
operations, with the same pivot orders.

\emph{Step 2: principal parts.}  Let $\mathfrak p=(P_0)$ with $P_0\in A$ monic
irreducible of degree $d$, and put $\bar d=\kappa d$, so that $\tau^{\bar d}$
is the $q^d$-th power map.  Say that a series $\sum_iY_i\tau^i$ over
$N^{1/P_*}$ is \emph{integral below} $m$ if every $Y_i$ with $i<m$ is
integral at every place above $\mathfrak p$.  By the valuation of the $D_j$
recalled above, $e$ is integral below $\bar d$.  Exclude the finitely many
$\mathfrak p$ at which some coefficient of $P$ or $Q$ is not integral or some
pivot leading coefficient is not a unit.  A sum of series integral below
$m_1$ and $m_2$ is integral below $\min(m_1,m_2)$; a product $YY'$ with $Y$ of
order at least $-o$ and $Y'$ of order at least $-o'$ is integral below
$\min(m_1-o',m_2-o)$; and the inverse of $\lambda\tau^{a'}(1+w)$, with
$\lambda$ a unit, is integral below $m-2|a'|$ if the series is integral below
$m$; taking $p$-th roots preserves integrality.  Since the elimination is a
fixed finite sequence of these operations, there is $c_0\ge0$, independent of
$\mathfrak p$, such that $\rho$ and $R$ are integral below $\bar d-c_0$.

Let $\rho_0$ and $R_0$ be the truncations of $\rho$ and $R$ below $\bar d-c_0$.
Since $\rho G=0$ and $GR=0$,
\[
  \rho_0GR_0=(\rho-\rho_0)\,G\,(R-R_0),
\]
which has order at least $2(\bar d-c_0)$.  Fix $s\ge0$ and let $d$ be large.
The coefficient of $\tau^{\bar d+s}$ in $\rho_0GR_0$ is then $0$.  In
$\rho_0QR_0$ every coefficient is integral.  Write $e=e_{<d}+e_{\ge d}$, where
$e_{<d}=\sum_{j<d}D_j^{-1}\tau^{\kappa j}$ has integral coefficients.  For
$j<d$, the congruence
\[
  \theta^{q^{d+i}}-\theta^{q^i}=(\theta^{q^d}-\theta)^{q^i}\in\mathfrak p^{q^i}
\]
and $D_{d+j}=D_d^{\,q^j}\prod_{i=1}^{j}(\theta^{q^{d+i}}-\theta)^{q^{j-i}}$ give
$D_{d+j}/D_d^{\,q^j}\equiv D_j\pmod{\mathfrak p^{q^j}}$; as $D_j$ is a unit at
$\mathfrak p$ and $v_{\mathfrak p}(D_d^{\,q^j})=q^j$, the difference
$D_{d+j}^{-1}-D_j^{-1}D_d^{-q^j}$ is integral at $\mathfrak p$.  Only the terms
of $e_{\ge d}$ with $\kappa j\le s$ contribute to the coefficient of
$\tau^{\bar d+s}$, and replacing $D_{d+j}^{-1}$ by $D_j^{-1}D_d^{-q^j}$ changes
it by an integral amount; after this replacement $e_{\ge d}$ becomes
$e\,D_d^{-1}\tau^{\bar d}$ in the relevant range of indices.  Since
$\rho_0e$ agrees with $\rho e$ below $\bar d-c_0$ and $PR_0$ agrees with $PR$
there, we obtain that
\begin{equation}\label{eq:principal}
  \sum_{i+l=s}u_i\bigl(D_d^{-1}X_l^{\,q^d}\bigr)^{p^i}
\end{equation}
is integral at every place above $\mathfrak p$, for every $\mathfrak p$ outside
a finite set and of sufficiently large degree $d$ (depending on $s$).  Here
$u_i$ is a row, powers of matrices are taken entrywise, and each summand is a
row times a matrix.

\emph{Step 3: separating the inseparable parts.}  The element $\theta$ is a
$p$-basis of $N$, so every matrix $X_l$ over $N^{1/P_*}$ can be written
uniquely as $X_l=\sum_{b=0}^{P_*-1}X_{l,b}\,\theta^{b/P_*}$ with matrices
$X_{l,b}$ over $N$.  Put
\[
  X'_{l,j}=\sum_{b=j}^{P_*-1}\binom bj X_{l,b}\,\theta^{(b-j)/P_*}
  \qquad(0\le j<P_*),
\]
a unitriangular change of coefficients.  Let $\sigma\in\Gal(N/k)$, extended to
$N^{1/P_*}$ so as to fix $\theta^{1/P_*}$.  Let $\mathfrak p$ be as in Step 2,
unramified in $N$, and such that the entries of the $u_i$ and of the
$X_{l,b}$ with $i,l\le s$ are integral at the places above it (this excludes
finitely many $\mathfrak p$), and let $\mathfrak P$ be a place of $N$ above it
whose Frobenius element is $\sigma$.  Let $\alpha\in\mathbb F_{q^d}$ be the residue
of $\theta$ at $\mathfrak P$ and $t=\theta-\alpha$, a uniformizer of the
completion $N_{\mathfrak P}$; normalize the valuation by $v(t)=1$ and extend
it to $N^{1/P_*}$.  Since $\theta^{q^d}-\theta=t^{q^d}-t$ and
$D_{d-1}^{\,q}\equiv\prod_{i=1}^{d-1}(\alpha-\alpha^{q^i})=P_0'(\alpha)
\pmod t$,
\begin{equation}\label{eq:Dd}
  D_d=-P_0'(\alpha)\,t\,(1+O(t)),\qquad P_0'(\alpha)\ne0 .
\end{equation}
For $y\in N$ integral at $\mathfrak P$ we have $y^{q^d}\equiv\sigma(y)$ modulo
$\mathfrak P$, and $\theta^{q^d/P_*}=\alpha^{1/P_*}+t^{q^d/P_*}$ with
$\alpha^{1/P_*}=\theta^{1/P_*}-t^{1/P_*}$.  Hence, for $d$ large,
\begin{equation}\label{eq:frac}
  X_l^{\,q^d}\equiv\sum_{j=0}^{P_*-1}(-1)^j\,t^{j/P_*}\,\sigma(X'_{l,j})
  \pmod{v\ge1}.
\end{equation}
(The right side is not the expansion of $X_l^{q^d}$ in powers of $t^{1/P_*}$,
since the entries of $\sigma(X'_{l,j})$ have their own expansions; only the
valuations and residues of these fixed elements are used below.)  Substituting
\eqref{eq:Dd} and \eqref{eq:frac} into \eqref{eq:principal}, and using
$t^{-p^i}O(t^{p^i})=O(1)$ for the error terms, we find that
\[
  \sum_{i\le s}\ \sum_{j<P_*}\varepsilon_{ij}\,P_0'(\alpha)^{-p^i}\,
  t^{-p^i(1-j/P_*)}\,g_{ij}
  \qquad\text{with}\qquad g_{ij}=u_i\,\sigma\bigl(X'_{s-i,j}\bigr)^{p^i}
\]
is integral at $\mathfrak P$, where $\varepsilon_{ij}=\pm1$.  The rows $g_{ij}$
have entries in $N^{1/P_*}$ and do not depend on $\mathfrak p$.

Fix an entry and suppose that some $g_{ij}$ has a nonzero entry there.  Let
$e_{\max}>0$ be the largest exponent $p^i(1-j/P_*)$ among the $(i,j)$ with
nonzero entry, and let $I_{\max}$ be the set of $i$ for which it is attained;
for each $i$ it is attained by at most one $j=j_i$.  For all $\mathfrak p$
outside a finite set these finitely many nonzero entries are units at
$\mathfrak P$, so that the expansion of each of them in powers of
$t^{1/P_*}$ begins with its residue; hence the terms with exponent less than
$e_{\max}$ do not contribute to the coefficient of $t^{-e_{\max}}$, which is
$\sum_{i\in I_{\max}}\varepsilon_{ij_i}P_0'(\alpha)^{-p^i}\,\overline{g_{ij_i}}$,
where the bar denotes the residue; it must vanish.  Let
$i_1=\max I_{\max}$ and
$\Pi(Y)=\sum_{i\in I_{\max}}\varepsilon_{ij_i}\,g_{ij_i}^{P_*}\,
Y^{P_*(p^{i_1}-p^i)}\in N[Y]$ (the chosen entries), a nonzero polynomial whose
reduction vanishes at $P_0'(\alpha)$.  Let $\Psi_1=\prod_{\gamma\in\Gal(N/k)}
\gamma(\Pi)\in k[Y]$, and let $\Psi\in\Fq[X,Y]$ be obtained by clearing
denominators and renaming $\theta$ as $X$.  Then $\Psi\ne0$ and
$\Psi(\alpha,P_0'(\alpha))=0$ for every $\mathfrak p=(P_0)$ outside a finite
set that has a place with Frobenius $\sigma$, of large degree.  By
\ref{C3} there are at least $cq^d/d$ such $P_0$ of degree $d$ for infinitely
many $d$, contradicting \Cref{lem:count}.  Hence, for every $s$, every $i\le s$,
every $j$ and every $\sigma$,
\[
  u_i\,\sigma\bigl(X'_{s-i,j}\bigr)^{p^i}=0 .
\]

\emph{Step 4: descent to $k$.}  Take $i=i_0$ and $s=i_0+l$ with $l\le L_0$, and
let $u'$ be the row of $p^{i_0}$-th roots of the entries of $u_{i_0}$, which is
nonzero.  Then $u'\sigma(X'_{l,j})=0$ for all $j$, and since the change from
the $X_{l,b}$ to the $X'_{l,j}$ is unitriangular with coefficients
$\binom bj\theta^{(b-j)/P_*}$, also $u'\sigma(X_{l,b})=0$ for all $b$.  Let
$\mathcal U\subseteq N^n$ be the $N$-span of the columns of the matrices
$\sigma(X_{l,b})$, for all $\sigma\in\Gal(N/k)$, all $b$ and all $l\le L_0$.
It is stable under $\Gal(N/k)$, and it is not all of $N^n$, since otherwise
$u'=0$.  By \ref{C5} there is a nonzero row $a\in k^n$ annihilating
$\mathcal U$.  Then $aX_{l,b}=0$ for all $b$, so
$aX_l=\sum_b(aX_{l,b})\theta^{b/P_*}=0$ for all $l\le L_0$, contradicting
Step 1.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:Ax}}{Theorem 3.1}}
If $n=0$, the assertion is $\dim V\ge\dim\mathcal W$ for $V=\Zcl(\mathcal W)$.
Steps~1 and~2 of the proof of \Cref{lem:formal} use neither $F$ nor the
hypothesis on $\dim V$, so they apply with $n=0$ and $F$ empty; then $f$ is
empty, and the surjective homomorphism $L_1[[U]]\to L_1[[T]]$,
$U\mapsto\eta$, of Step~2 gives $\dim V=m_1=\dim L_1[[U]]\ge\dim L_1[[T]]=
\dim\mathcal W$.  So we may assume $n\ge1$.  Let $w=(X,Y,Z)$, $V=\Zcl(\mathcal W)$, and
$F=(Y_1-e(X_1),\dots,Y_n-e(X_n))$, additive power series with coefficients in
$k\subseteq C$ that vanish on $\mathcal W$.  Suppose that $\dim V<n+\dim
\mathcal W$.  By \Cref{lem:formal} there is a nonzero row $L$ over $C[[\tau]]$
such that $\sum_iL_i(F_i)$ vanishes on the formal completion of the algebraic
subgroup $H$ generated by $V$.  The group $H$ is connected, so by
\Cref{lem:vector} it is the image $P_H(C^j)$ of an additive polynomial map
$P_H$ which has an additive polynomial left inverse; we write
$P_H(t)=(P(t),Q(t),P_Z(t))$ according to the coordinates $(X,Y,Z)$.  This map
is an isomorphism of $\Ga^j$ onto $H$, so it identifies
their formal completions at $0$.  Hence $L(Q-eP)=0$, and $G=Q-eP$ has the
nonzero left kernel vector $L$.  Let $R$ be a matrix whose columns form a
basis of the right kernel of $G$ over $\Dhat$.  By \Cref{lem:matrix} there is a
nonzero $a\in k^n$ with $aPR=0$.  Over a division ring, a row that annihilates
the right kernel of $G$ lies in the left row space of $G$; so $aP=cG$ for a
row $c$ over $\Dhat$.  Choose $b\ge0$ such that $\tau^bc$ has entries in
$C[[\tau]]$; then $\tau^baP=(\tau^bc)(Q-eP)$.  The germ $\mathcal W$ lies in
the formal completion of $H$, so it corresponds under the parametrization to
an irreducible formal germ $\mathcal W'$ at $0$ of $C^j$ on which
$(P(t),Q(t))$ restricts to $(X,Y)$; as $Y-e(X)$ vanishes on $\mathcal W$,
$Q(t)-e(P(t))$ vanishes on $\mathcal W'$, and therefore so does
$\tau^baP(t)=(a\cdot P(t))^{p^b}$.  Thus $(a\cdot X)^{p^b}$, and since the ideal
of $\mathcal W$ is prime also $a\cdot X$, vanishes on $\mathcal W$, contrary to
the hypothesis.  \qed

\section{Countable bases and a relative predimension}
\label{sec:base}

\subsection{Affinoid facts}
For $j\ge0$ and $n\ge1$ let $\mathbb B_j^n=\{w\in\Ci^n:|w_i|\le q^j\}$, the
affinoid polydisc whose algebra is the Tate algebra
$\mathcal T_{n,j}=\Ci\langle\theta^{-j}w_1,\dots,\theta^{-j}w_n\rangle$.  We use
the following standard facts \cite{BGR84}; see
\cite[Theorem~1.1.5, \S1.2]{ConB08}.
\begin{enumerate}[label=(C\arabic*),leftmargin=*,start=6]
\item\label{C6} $\mathcal T_{n,j}$ and its quotients are Noetherian; the points
  of the affinoid space of a quotient $\mathcal T_{n,j}/\mathfrak a$ are the
  points of $\mathbb B_j^n$ at which $\mathfrak a$ vanishes, and they
  correspond to its maximal ideals; an affinoid algebra that is a field is
  finite over $\Ci$.  The irreducible components of the affinoid space are
  the zero sets of the finitely many minimal primes of $\mathfrak a$.
\item\label{C7} For a point $z\in\mathbb B_j^n$ with maximal ideal
  $\mathfrak m_z$, the completion of the local ring of $\mathcal T_{n,j}$ at
  $\mathfrak m_z$ is $\Ci[[w-z]]$.  (Translation by $z$ is an automorphism of
  $\mathcal T_{n,j}$ \cite[Exercise~1.2.8(4)]{ConB08}, so take $z=0$; then
  $\mathfrak m_0=(w_1,\dots,w_n)$, and splitting a series at total degree $r$
  gives $\mathcal T_{n,j}=\Ci[w]_{<r}\oplus(w)^r\mathcal T_{n,j}$, so
  $\mathcal T_{n,j}/\mathfrak m_0^r\cong\Ci[w]/(w)^r$ and the completion is
  $\varprojlim\Ci[w]/(w)^r=\Ci[[w]]$.)
\end{enumerate}
Since $e$ is entire, each $e(w_i)$ restricts to an element of
$\mathcal T_{n,j}$; so for a finite set $\Sigma$ of polynomials in $2n$
variables over $\Ci$, the set
\[
  X_{\Sigma,j}=\{w\in\mathbb B_j^n:\ P(w,e(w))=0\ \text{for all }P\in\Sigma\}
\]
is the affinoid space of $\mathcal T_{n,j}/\mathfrak a_\Sigma$, where
$\mathfrak a_\Sigma$ is generated by the $P(w,e(w))$.  A function is
\emph{constant} on an irreducible component $Z$ if it is constant at the
points of $Z$, equivalently if it differs from a constant by an element of the
minimal prime of $Z$.

\subsection{Analytically closed fields}
\begin{definition}\label{def:closed}
A subfield $B\subseteq\Ci$ is \emph{analytically closed} if
\begin{enumerate}[label=(\roman*)]
\item $B$ is algebraically closed, $k\subseteq B$, $e(B)\subseteq B$ and
  $e^{-1}(B)\subseteq B$; and
\item for every $n\ge1$, every finite set $\Sigma$ of polynomials over $B$ in
  $2n$ variables, every $j\ge0$, every irreducible component $Z$ of
  $X_{\Sigma,j}$ and every nonzero $a\in A^n$ such that $a\cdot w$ is constant
  on $Z$, the constant value lies in $B$.
\end{enumerate}
\end{definition}

By~\ref{C1}, condition~(i) gives $e(B)=B$ and $\pit A=e^{-1}(0)\subseteq B$.
Condition~(ii) applied to a component that is a single point $z$ shows that
every isolated point of an $X_{\Sigma,j}$ has its coordinates in $B$.

\begin{lemma}\label{lem:countable}
Every countable subset of $\Ci$ is contained in a countable analytically
closed subfield of $\Ci$.
\end{lemma}

\begin{proof}
Let $B_0$ be the field generated over $k$ by the given countable set.  Given
a countable field $B_i$, let $B_{i+1}$ be the algebraic closure in $\Ci$ of
the field generated by $B_i$, by $e(B_i)$, by $e^{-1}(B_i)$, and by the
constant values in~(ii) for all finite sets $\Sigma$ of polynomials over
$B_i$.  This field is countable: $e^{-1}(b)$ is a coset of the countable group
$\pit A$; there are countably many $\Sigma$, $n$, $j$ and $a$; and by~\ref{C6}
each $X_{\Sigma,j}$ has finitely many irreducible components.  The union $B$
of the chain $B_0\subseteq B_1\subseteq\cdots$ is countable and algebraically
closed, satisfies $e(B)\cup e^{-1}(B)\subseteq B$, and satisfies~(ii) because
each finite set $\Sigma$ of polynomials over $B$ is defined over some $B_i$.
\end{proof}

\subsection{Strictness}
For a subfield $B\subseteq\Ci$ and $z\in\Ci^n$ put
\[
  \ldim_k(z/B)=\dim_k\Bigl(\bigl(B+\textstyle\sum_ikz_i\bigr)\big/B\Bigr),
  \qquad
  \delta(z/B)=\trdeg_BB(z,e(z))-\ldim_k(z/B).
\]

\begin{lemma}\label{lem:strict}
Let $B$ be analytically closed and let $z\in\Ci^n$ with $\ldim_k(z/B)\ge1$.
Then $\delta(z/B)\ge1$.
\end{lemma}

\begin{proof}
Choose coordinates $z'$ of $z$ forming a $k$-basis of
$(B+\sum_ikz_i)/B$.  Every other coordinate satisfies $a_0z_i=\sum_ja_jz'_j+
a_0\beta$ with $a_j\in A$, $a_0\ne0$ and $\beta\in B$, so
$C_{a_0}(e(z_i))=\sum_jC_{a_j}(e(z'_j))+e(a_0\beta)$ with $e(a_0\beta)\in B$,
and $e(z_i)$ is algebraic over $B(z',e(z'))$.  Hence $\delta(z/B)=
\delta(z'/B)$, and we may assume that $z_1,\dots,z_n$ are $k$-linearly
independent modulo $B$, $n\ge1$; then $a\cdot z\notin B$ for every nonzero
$a\in A^n$.

Let $V=\Loc_B(z,e(z))$, an irreducible variety over the algebraically closed
field $B$ of dimension $\trdeg_BB(z,e(z))$, and let $\Sigma$ be a finite set of
polynomials over $B$ with zero set $V$.  Choose $j$ with $z\in\mathbb B_j^n$
and an irreducible component $Z$ of $X_{\Sigma,j}$ containing $z$, with
minimal prime $\mathfrak p_Z$ and affinoid algebra
$\mathcal T_Z=\mathcal T_{n,j}/\mathfrak p_Z$, a domain.  If a nonzero
$a\in A^n$ had $a\cdot w$ constant on $Z$, the constant would be $a\cdot z$,
which would lie in $B$ by~(ii); this is not the case.  In particular $Z$ is not
a point, so by~\ref{C6} $\mathcal T_Z$ is not a field and the maximal ideal
$\mathfrak m$ of $z$ in $\mathcal T_Z$ is nonzero.

Let $\mathcal R=(\mathcal T_Z)_{\mathfrak m}$, a Noetherian local domain of
positive dimension, and $\widehat{\mathcal R}$ its completion, a quotient of
$\Ci[[w-z]]$ by~\ref{C7}.  Let $\mathfrak P$ be a minimal prime of
$\widehat{\mathcal R}$.  Since $\mathcal R\to\widehat{\mathcal R}$ is flat,
going down shows that $\mathfrak P\cap\mathcal R$ is a minimal prime of
$\mathcal R$, that is, $0$ \cite[Theorem~9.5]{Mat89}, \cite[Tag~00HS]{Stacks}.
Hence no nonzero element of $\mathcal R$ lies in $\mathfrak P$; in particular
$a\cdot(w-z)\notin\mathfrak P$ for every nonzero $a\in A^n$, and
$\mathfrak P$ is not the maximal ideal (which contracts to
$\mathfrak m\ne0$), so $h\defeq\dim\widehat{\mathcal R}/\mathfrak P\ge1$.
Consider the irreducible formal germ $\mathcal W$ at the origin of
$\Ci^n\times\Ci^n$ whose ideal is the kernel of
$\Ci[[X,Y]]\to\widehat{\mathcal R}/\mathfrak P$, $X\mapsto w-z$,
$Y\mapsto e(w-z)$.  This map is surjective, so $\dim\mathcal W=h$.  On
$\mathcal W$ we have $Y=e(X)$, and no nonzero $k$-linear combination of the
$X_i$ vanishes (clear denominators).  Since $e(w)-e(z)=e(w-z)$, every
polynomial over $B$ vanishing on $V$, translated by $(z,e(z))$, vanishes on
$\mathcal W$; so $\Zcl(\mathcal W)$ is contained in the translate of $V$ by
$-(z,e(z))$.  \Cref{thm:Ax}, with $C=\Ci$ and no further coordinates, gives
$\dim V\ge n+h\ge n+1$, that is, $\delta(z/B)\ge1$.
\end{proof}

\subsection{Domains and predimension}
Fix an analytically closed field $B$.  A \emph{domain} is a $k$-subspace
$D\subseteq\Ci$ with $B\subseteq D$ and $\dim_k(D/B)<\infty$.  For a domain $D$
let $L_D$ be the subfield of $\Ci$ generated by $D\cup e(D)$ and
$F_D=L_D^{\mathrm{alg}}$, and put
\begin{gather*}
  \delta(D/B)=\trdeg_BL_D-\dim_k(D/B),\\
  \delta(D'/D)=\trdeg_{L_D}L_{D'}-\dim_k(D'/D)=\delta(D'/B)-\delta(D/B)
\end{gather*}
for domains $D\subseteq D'$.  A domain $D$ is \emph{strong} if
$\delta(D'/D)\ge0$ for every domain $D'\supseteq D$.

\begin{lemma}\label{lem:predim}
Let $D,D',D_1,D_2$ be domains.
\begin{enumerate}[label=(\alph*)]
\item If $b$ is a $k$-basis of $D$ modulo $B$, then $L_D$ is algebraic over
  $B(b,e(b))$, so $\delta(D/B)=\delta(b/B)$; in particular $\delta(D/B)\ge0$,
  with equality for $D=B$.
\item $\delta((D_1+D_2)/B)+\delta((D_1\cap D_2)/B)\le\delta(D_1/B)+\delta(D_2/B)$.
\item Let $B'\supseteq B$ be a subfield of $\Ci$ with $e(B')\subseteq B'$, and
  let $D\subseteq D'$ with $D\subseteq B'$.  Then
  \[
    \delta(D'/D)\ \ge\ \delta((D'\cap B')/D)+\Bigl(\trdeg_{B'}B'(D',e(D'))-
    \dim_k\bigl((D'+B')/B'\bigr)\Bigr),
  \]
  and if $B'$ is analytically closed and $D'\not\subseteq B'$, the last
  bracket is at least $1$.
\item $B$ is strong.  For every domain $D_0$, a domain $D\supseteq D_0$ for which
  $\delta(D/B)$ is minimal is strong.  If $D$ is strong and $\delta(D'/D)=0$,
  then $D'$ is strong.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An element of $D$ has the form $\beta+\sum_ic_ib_i$ with $\beta\in B$ and
$c_i=a_i/a_0$, $a_i\in A$, $a_0\ne0$; its exponential $y$ satisfies
$C_{a_0}(y)=e(a_0\beta)+\sum_iC_{a_i}(e(b_i))$, with $e(a_0\beta)\in B$, so it
is algebraic over $B(b,e(b))$.  The inequality is
\Cref{lem:strict} for $D\ne B$, and $L_B=B$.

(b) Since $e$ is additive, $L_{D_1+D_2}$ is the compositum of $L_{D_1}$ and
$L_{D_2}$, and $L_{D_1\cap D_2}\subseteq L_{D_1}\cap L_{D_2}$.  For subfields
$L_1,L_2$ of finite transcendence degree over $B$,
$\trdeg_B(L_1L_2)+\trdeg_B(L_1\cap L_2)\le\trdeg_BL_1+\trdeg_BL_2$: extend a
transcendence basis of $L_1\cap L_2$ to transcendence bases of $L_1$ and of
$L_2$; their union contains one of $L_1L_2$.  The dimensions satisfy the
modular law.

(c) Let $\beta$ be a $k$-basis of $D'\cap B'$ modulo $D$ and extend it by
$\gamma$ to a basis of $D'$ modulo $D$; then $\gamma$ is a basis of $D'+B'$
modulo $B'$.  By (a), $L_{D'}$ is algebraic over $L_{D'\cap B'}(\gamma,
e(\gamma))$ and $B'(D',e(D'))$ is algebraic over $B'(\gamma,e(\gamma))$.  Since
$L_{D'\cap B'}\subseteq B'$,
\[
  \trdeg_{L_D}L_{D'}\ \ge\ \trdeg_{L_D}L_{D'\cap B'}+
  \trdeg_{B'}B'(\gamma,e(\gamma)),
\]
and subtracting $\dim_k(D'/D)=\dim_k(D'\cap B'/D)+|\gamma|$ gives the
inequality.  The last bracket equals $\delta(\gamma/B')$, which is at least $1$
by \Cref{lem:strict} when $B'$ is analytically closed and $\gamma$ is nonempty.

(d) $\delta(D/B)\ge0=\delta(B/B)$ by (a).  If $\delta(D/B)$ is minimal among
domains containing $D_0$, then $\delta(D'/D)=\delta(D'/B)-\delta(D/B)\ge0$ for
$D'\supseteq D$.  If $D$ is strong and $\delta(D'/D)=0$, then
$\delta(D''/D')=\delta(D''/D)\ge0$ for $D''\supseteq D'$.
\end{proof}

\section{Kummer theory over algebraically closed constants}
\label{sec:kummer}

\subsection{The adjoint and the pairing}
Let $B$ be an algebraically closed field containing $k$.  The ring $B[\tau]$
of additive polynomials embeds in the Laurent ring $B[\tau,\tau^{-1}]$, which
acts faithfully on $B$ by $\tau^{-1}(z)=z^{1/p}$.  The \emph{adjoint}
\[
  \Bigl(\sum_ic_i\tau^i\Bigr)^{*}=\sum_i\tau^{-i}c_i,\qquad\text{that is,}\qquad
  f^*(z)=\sum_i(c_iz)^{p^{-i}},
\]
is an involutive anti-automorphism of $B[\tau,\tau^{-1}]$ \cite{Ore33,Poo96}.
For $a\in A\smallsetminus\{0\}$ let $\Delta[a]=\{\lambda\in B:C_a^*(\lambda)=0\}$
and $\Delta=\bigcup_a\Delta[a]$.  For a field $L\supseteq B$ let
$\AS(L)=\{h^p-h:h\in L\}$, an additive subgroup.

The pairing in the following lemma is the $\Fp$-valued pairing found
independently by Elkies and Poonen \cite{Poo96}, and the identity~(e) is
\cite[Proposition~18]{Poo96}, also due to them; the corresponding pairing of
$A$-modules \cite[Corollary~11]{Poo96} was found independently by Taguchi
\cite{Tag95}.  We include the short proofs of the properties used.

\begin{lemma}\label{lem:pairing}
Let $a,b\in A\smallsetminus\{0\}$.
\begin{enumerate}[label=(\alph*)]
\item For $\lambda\in B$ there are a unique $T\in B[\tau]$ and a unique $c\in B$
  with $\lambda C_a=(\tau-1)T+c$, and $c=C_a^*(\lambda)$.  So
  $\lambda\in\Delta[a]$ if and only if $\lambda C_a=(\tau-1)T_\lambda$ for some
  (unique) $T_\lambda=T_\lambda^{(a)}\in B[\tau]$; then
  $T_\lambda(z)^p-T_\lambda(z)=\lambda C_a(z)$.
\item $\#\Delta[a]=\#C[a]$, and $\langle\lambda,\xi\rangle_a=T^{(a)}_\lambda(\xi)$
  is a perfect $\Fp$-bilinear pairing $\Delta[a]\times C[a]\to\Fp$.
\item $\Delta[a]\subseteq\Delta[ab]$ and $\langle\lambda,\xi\rangle_{ab}=
  \langle\lambda,C_b\xi\rangle_a$ for $\lambda\in\Delta[a]$, $\xi\in C[ab]$;
  moreover $C_b^*(\Delta[a])\subseteq\Delta[a]$ and
  $\langle C_b^*\lambda,\xi\rangle_a=\langle\lambda,C_b\xi\rangle_a$.
\item $\Delta[a]\cup C[a]\subseteq k^{\mathrm{sep}}$, the separable closure of
  $k$ in $B$; and if $g$ is an automorphism of $B$ over $k$ or an element of
  $\Gal(k^{\mathrm{sep}}/k)$, then $g\Delta[a]=\Delta[a]$, $gC[a]=C[a]$ and
  $\langle g\lambda,g\xi\rangle_a=\langle\lambda,\xi\rangle_a$ for
  $\lambda\in\Delta[a]$, $\xi\in C[a]$.
\item For $f\in B[\tau]$, $c\in B$, a field $L\supseteq B$ and $y\in L$,
  $f^*(c)\,y-c\,f(y)\in\AS(L)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $c'\in B$ and $i\ge1$, $c'\tau^i=(\tau-1)c'^{1/p}\tau^{i-1}+
c'^{1/p}\tau^{i-1}$.  By induction every $f\in B[\tau]$ is $(\tau-1)T+f^*(1)$;
for $f=\lambda C_a$ we get $f^*(1)=C_a^*(\lambda)$.  The decomposition is unique
because a nonzero $(\tau-1)T$ has positive degree.

(b) Let $D_a=\kappa\deg a$.  The polynomial $C_a$ has degree $p^{D_a}$ and
coefficient $a\ne0$ of $Y$, so it is separable and $\#C[a]=p^{D_a}$.  The
polynomial $C_a^*(z)^{p^{D_a}}$ is additive of degree $p^{D_a}$ with nonzero
coefficient of $z$ (the leading coefficient of $a$), so it is separable and
$\#\Delta[a]=p^{D_a}$.  For $\xi\in C[a]$, $T_\lambda(\xi)^p-T_\lambda(\xi)=0$,
so $T_\lambda(\xi)\in\Fp$; the pairing is additive in $\xi$, and in $\lambda$
by uniqueness.  If $T_\lambda$ vanishes on $C[a]$, then, having degree
$p^{D_a-1}<\#C[a]$, it is zero, so $\lambda=0$.  Thus $\Delta[a]\to
\operatorname{Hom}(C[a],\Fp)$ is injective between groups of the same order,
and the pairing is perfect.

(c) Since $A$ is commutative, $C_{ab}^*=C_b^*C_a^*=C_a^*C_b^*$, which gives
both inclusions.  By uniqueness $T^{(ab)}_\lambda=T^{(a)}_\lambda C_b$, which
gives the first identity.  By (a), $\lambda C_b=(\tau-1)G+C_b^*(\lambda)$
for some $G$; multiplying on the right by $C_a$ and comparing with
$\lambda C_aC_b=(\tau-1)T^{(a)}_\lambda C_b$ gives
$T^{(a)}_\lambda C_b=GC_a+T^{(a)}_{C_b^*\lambda}$, and evaluating at $\xi\in C[a]$
gives the second identity.

(d) $C[a]\subseteq k^{\mathrm{sep}}$ because $C_a\in A[Y]$ is separable
\ref{C2}, and $\Delta[a]\subseteq
k^{\mathrm{sep}}$ because $\Delta[a]$ is the set of roots of
$C_a^*(z)^{p^{D_a}}$, a separable polynomial with coefficients in $k$, by the
proof of~(b).  Let $g$ be an automorphism of $B$ over $k$.  It fixes the
coefficients of $C_a$ and commutes with $p$-th roots, so it maps $C[a]$ and
$\Delta[a]$ into themselves, hence onto themselves (they are finite), and
$g(T_\lambda)=T_{g\lambda}$ by uniqueness in~(a); applying $g$ to
$T_\lambda(\xi)\in\Fp$ gives $\langle g\lambda,g\xi\rangle_a=
\langle\lambda,\xi\rangle_a$.  An element $g$ of $\Gal(k^{\mathrm{sep}}/k)$
extends to an automorphism $\tilde g$ of $B$ over $k$: it extends uniquely to
the algebraic closure $k^{\mathrm{alg}}\subseteq B$ of $k$, which is purely
inseparable over $k^{\mathrm{sep}}$; this extends to $k^{\mathrm{alg}}(\Xi)$,
for a transcendence basis $\Xi$ of $B$ over $k^{\mathrm{alg}}$, by fixing $\Xi$;
and then to the algebraic closure $B$ of $k^{\mathrm{alg}}(\Xi)$
\cite[Tag~09GU]{Stacks}; the extension is onto because its image is
algebraically closed and $B$ is algebraic over $k^{\mathrm{alg}}(\Xi)$.  Since
$\tilde g$ agrees with $g$ on
$k^{\mathrm{sep}}\supseteq\Delta[a]\cup C[a]$, the assertions for $g$ follow
from those for $\tilde g$.

(e) Write $f=\sum_if_i\tau^i$ and $x_i=(f_ic)^{p^{-i}}y\in L$.  Then
$f^*(c)y-cf(y)=\sum_i(x_i-x_i^{p^i})$, and $x^{p^i}-x=\sum_{r<i}
\bigl((x^{p^r})^p-x^{p^r}\bigr)\in\AS(L)$.
\end{proof}

\subsection{A centralizer}
The ring $B[\tau]$ has a left and a right division algorithm because $B$ is
perfect \cite{Ore33}, so it has a skew field of fractions $\Drat$ containing
$B[\tau,\tau^{-1}]$, and the adjoint extends to an involutive
anti-automorphism of $\Drat$.

\begin{lemma}\label{lem:centralizer}
The centralizer of $C_\theta$ in $\Drat$ is $\{C_aC_b^{-1}:a,b\in A,\ b\ne0\}$,
and the centralizer of $C_\theta^*$ is $\{C_a^*(C_b^*)^{-1}:a,b\in A,\ b\ne0\}$.
\end{lemma}

\begin{proof}
The second statement follows from the first by applying the adjoint.  Recall
$C_\theta=\theta+\tau^\kappa$.

\emph{Laurent polynomials.}  Let $f=\sum_{i=i_1}^{i_2}f_i\tau^i\in
B[\tau,\tau^{-1}]$, $f_{i_1}\ne0\ne f_{i_2}$, commute with $C_\theta$.  The
coefficient of $\tau^i$ in $fC_\theta-C_\theta f$ is
$f_i(\theta^{p^i}-\theta)+f_{i-\kappa}-f_{i-\kappa}^{\,q}$.  At $i=i_1$ this gives
$\theta^{p^{i_1}}=\theta$, so $i_1=0$, since $\theta$ is transcendental over
$\Fp$.  By induction on $i$, $f_i=0$ unless $\kappa\mid i$, since
$\theta^{p^i}\ne\theta$ for $i\ne0$.  At $i=i_2+\kappa$ it gives
$f_{i_2}^{\,q}=f_{i_2}$, so $f_{i_2}\in\Fq$, and $i_2=\kappa N$.  Then
$f-f_{i_2}C_{\theta^N}$ commutes with $C_\theta$ and has smaller degree; by
induction $f=C_a$ for some $a\in A$.

\emph{Fractions.}  Let $d\in\Drat$ commute with $C_\theta$.  The set
$I_d=\{\beta\in B[\tau]:d\beta\in B[\tau]\}$ is a nonzero right ideal, hence
principal, $I_d=\beta B[\tau]$; and $C_\theta I_d\subseteq I_d$, so
$C_\theta\beta=\beta c_0$ with $c_0\in B[\tau]$.  Taking adjoints,
$\beta^*C_\theta^*=c_0^*\beta^*$, so the finite set $\ker\beta^*\subseteq B$
is an $\Fp$-space stable under $C_\theta^*$; hence it is killed by
$a(C_\theta^*)=C_{a(\theta)}^*$ for some nonzero $a\in\Fp[X]$.  Write
$\beta^*=\tau^{-M}\beta_1$ and $C_{a(\theta)}^*=\tau^{-D}\gamma_1$ with
$\beta_1,\gamma_1\in B[\tau]$ separable (nonzero coefficient of $\tau^0$).
Then $\ker\beta_1\subseteq\ker\gamma_1$, and right division
$\gamma_1=s'\beta_1+r$, $\deg r<\deg\beta_1$, forces $r=0$, since $r$ vanishes
on the $p^{\deg\beta_1}$ elements of $\ker\beta_1$.  So
$C_{a(\theta)}^*=s\beta^*$ with $s\in B[\tau,\tau^{-1}]$, and
$C_{a(\theta)}=\beta s^*$.  Hence $dC_{a(\theta)}=(d\beta)s^*$ is a Laurent
polynomial commuting with $C_\theta$, so it equals $C_{a'}$ for some $a'\in A$,
and $d=C_{a'}C_{a(\theta)}^{-1}$.
\end{proof}

\subsection{Openness}
Let $L$ be a finitely generated field extension of $B$ and $y\in L^n$.  Fix an
algebraic closure of $L$.  A \emph{coherent system of division points} of $y$
is a family $(y_c)_{c\in A\smallsetminus\{0\}}$ of points $y_c$ of the algebraic
closure, with $y_1=y$ and $C_{c'}(y_{cc'})=y_c$ coordinatewise.  Since
$C_c$ is separable, the $y_c$ lie in $L^{\mathrm{sep}}$.  The \emph{Kummer map}
\[
  \Kum_y\colon\Gal(L^{\mathrm{sep}}/L)\to T_C^n,\qquad
  g\mapsto(gy_c-y_c)_c,
\]
is a continuous homomorphism, because all Carlitz torsion lies in $B\subseteq
L$ and is fixed by $\Gal(L^{\mathrm{sep}}/L)$.

\begin{theorem}\label{thm:kummer}
Let $B$ be an algebraically closed field containing $k$, let $L$ be a finitely
generated field extension of $B$, and let $y\in L^n$ be such that
$C_a(y)\notin B$ for every nonzero $a\in A^n$.  Then the image of
$\Gal(L^{\mathrm{sep}}/L)$ in $T_C^n$ under the Kummer map of a coherent system
of division points of $y$ is open.
\end{theorem}

\begin{proof}
\emph{Step 1: duality.}  For $\lambda\in\Delta^n$ choose $a$ with
$\lambda\in\Delta[a]^n$ and put $\langle\lambda,\xi\rangle=\sum_i\langle\lambda_i,
\xi_{i,a}\rangle_a$ for $\xi=(\xi_{i,c})\in T_C^n$; by
\Cref{lem:pairing}(c) this does not depend on $a$.  By \Cref{lem:pairing}(b)
and~(c) it identifies $\Delta^n$ with the group of continuous homomorphisms
$T_C^n\to\Fp$; as $T_C^n$ is a profinite group of exponent $p$, a closed
subgroup of $T_C^n$ is open if and only if its annihilator in $\Delta^n$ is
finite \cite[Section~2.9]{RZ10}.
Let $\Gamma$ be the image of $\Kum_y$, and let $\lambda\in\Delta[a]^n$.
Put $h=\sum_iT_{\lambda_i}^{(a)}(y_{i,a})\in L^{\mathrm{sep}}$.  Then
$h^p-h=\sum_i\lambda_iC_a(y_{i,a})=\sum_i\lambda_iy_i$, and for
$g\in\Gal(L^{\mathrm{sep}}/L)$, $\langle\lambda,\Kum_y(g)\rangle=g(h)-h$,
because the $T_{\lambda_i}$ have coefficients in $B$.  So $\lambda$ annihilates
$\Gamma$ if and only if $h\in L$, if and only if $\sum_i\lambda_iy_i\in\AS(L)$
(if $\sum_i\lambda_iy_i=h'^p-h'$ with $h'\in L$, then $h-h'\in\Fp$).  Hence it
suffices to show that $\mathcal H\cap\Delta^n$ is finite, where
\[
  \mathcal H=\Bigl\{\lambda\in B^n:\ \textstyle\sum_i\lambda_iy_i\in\AS(L)\Bigr\}.
\]

\emph{Step 2: $\mathcal H$ is a Zariski-closed subgroup of $B^n$.}  Let
$\mathcal X\subseteq\mathbb P^M_B$ be a normal projective variety over $B$
with function field $L$ (the normalization of any projective model; it is
finite over that model, hence projective), with homogeneous coordinates
$x_0,\dots,x_M$, none of which vanishes identically on $\mathcal X$ (discard those that do;
this embeds $\mathcal X$ in a smaller projective space), and put $\mathcal X_\iota=\mathcal X\cap\{x_\iota\ne0\}$, an
affine variety whose coordinate ring $\mathcal O(\mathcal X_\iota)$ is a
normal Noetherian domain.  For a prime divisor $E$ of $\mathcal X$ write $v_E$
for its valuation.  For a homogeneous form $F$ of degree $m$ that does not
vanish identically on $\mathcal X$, let $\operatorname{div}_0(F)$ be the Weil
divisor with multiplicity $v_E(F/x_\iota^m)$ at $E$, for any $\iota$ with
$E\cap\mathcal X_\iota\ne\emptyset$; this does not depend on $\iota$, because
$E$ meets $\mathcal X_\iota\cap\mathcal X_{\iota'}$ if it meets both, and
$x_{\iota'}/x_\iota$ is a unit there.  It is effective, since $F/x_\iota^m\in
\mathcal O(\mathcal X_\iota)$, and $\operatorname{div}_0(F^p)=
p\operatorname{div}_0(F)$.

Let $\Delta_1=\sum_En_EE$ be an effective Weil divisor with
$\operatorname{div}(y_i)+\Delta_1\ge0$ for all $i$.  For each $E$ with
$n_E>0$ choose a homogeneous form $F_E$ that vanishes on $E$ but not on
$\mathcal X$ (the homogeneous ideal of $E$ is strictly larger than that of
$\mathcal X$); then $F_E/x_\iota^{\deg F_E}$ lies in the prime ideal of
$E\cap\mathcal X_\iota$, so $v_E(F_E/x_\iota^{\deg F_E})\ge1$.  Put
$F=\prod_EF_E^{\,n_E}$, of degree $m$, and $\Delta_0=\operatorname{div}_0(F)$.
Then $\Delta_0\ge\Delta_1$, so $\operatorname{div}(y_i)+\Delta_0\ge0$ for all
$i$.  If $\sum_i\lambda_iy_i=h^p-h$ with $h\in L$, then at every prime divisor
where $h$ has a pole its order is multiplied by $p$ in $h^p-h$; so
$h\in L(\Delta_0)=\{f:\operatorname{div}(f)+\Delta_0\ge0\}\cup\{0\}$.

This is a finite-dimensional $B$-vector space.  For $f\in L(\Delta_0)$ and each
$\iota$, the element $s_\iota=fF/x_\iota^m\in L$ satisfies
$v_E(s_\iota)=v_E(f)+v_E(F/x_\iota^m)\ge0$ for every prime divisor $E$ meeting
$\mathcal X_\iota$, and these $E\cap\mathcal X_\iota$ are all the prime
divisors of $\mathcal X_\iota$; as $\mathcal O(\mathcal X_\iota)$ is a normal
Noetherian domain, it is the intersection of its localizations at height-one
primes \cite[Tag~031T]{Stacks}, so $s_\iota\in\mathcal O(\mathcal X_\iota)$.
Since $s_\iota x_\iota^m=s_{\iota'}x_{\iota'}^m$, the family $(s_\iota)$ is a
global section of $\mathcal O_{\mathcal X}(m)$, and $f\mapsto(s_\iota)_\iota$ is
$B$-linear and injective.  As $\mathcal O_{\mathcal X}(m)$ is coherent,
$\Gamma(\mathcal X,\mathcal O_{\mathcal X}(m))$ is finite-dimensional
\cite[II.5.19]{Har77}, and so is $L(\Delta_0)$; the same argument with $F^p$
applies to $L(p\Delta_0)$.
The map $h\mapsto h^p-h$ from $L(\Delta_0)$ to the finite-dimensional space
$L(p\Delta_0)$ is a homomorphism of vector groups, so its image is closed
\cite[Section~7.4]{Hum75}, and $\mathcal H$ is the preimage of this image
under the linear map $\lambda\mapsto\sum_i\lambda_iy_i$.

\emph{Step 3: an invariant subgroup.}  Suppose that $\mathcal H\cap\Delta^n$ is
infinite.  Let $k_1\subseteq B$ be a finitely generated field over which the
closed set $\mathcal H$ is defined, and $k_1'=k_1\cap k^{\mathrm{sep}}$, a
finite extension of $k$.  Every element of $\Gal(k^{\mathrm{sep}}/k_1')$
extends to an automorphism of $B$ over $k_1$ (restriction from the separable
closure of $k_1$ is surjective, and automorphisms of the algebraic closure of
$k_1$ in $B$ extend to $B$), which maps $\mathcal H$ to itself.  The roots of
$C_a^*$ lie in $k^{\mathrm{sep}}$, as $C_a^*(z)^{p^{D_a}}$ is separable over $k$.
Here $\chi$ is transported from \ref{C2} along a $k$-isomorphism between the
separable closures of $k$ in $\Ci$ and in $B$; it does not depend on the
choice, as $\Ahat^\times$ is abelian.  Let $g\in\Gal(k^{\mathrm{sep}}/k)$,
$\lambda\in\Delta[a]$ and $u\in A$ with
$u\equiv\chi(g)^{-1}\pmod a$.  By \Cref{lem:pairing}(c),(d), for $\xi\in C[a]$,
\[
  \langle g\lambda,\xi\rangle_a=\langle\lambda,g^{-1}\xi\rangle_a
  =\langle\lambda,C_u\xi\rangle_a=\langle C_u^*\lambda,\xi\rangle_a,
\]
so $g\lambda=C_u^*\lambda$.  The image under $\chi$ of the open subgroup
$\Gal(k^{\mathrm{sep}}/k_1')$ is open in $\Ahat^\times$ by~\ref{C2}, so it
contains $U_c=\Ahat^\times\cap(1+c\Ahat)$ for some nonzero $c\in A$, and with
the notation $C_u^*\lambda=C_{u'}^*\lambda$ for $u\in\Ahat$, $u'\in A$,
$u'\equiv u\pmod a$, we obtain $C_u^*\lambda\in\mathcal H$ for all
$\lambda\in\mathcal H\cap\Delta^n$ and $u\in U_c$.

Let $c'$ be $c$ times the product of the primes $\mathfrak p$ of $A$ with
$\#(A/\mathfrak p)=2$.  Every element of $c'\Ahat$ is a difference
$u_1-u_2$ of elements of $U_c$: at a prime dividing $c'$ take $u_2=1$ and
$u_1=1+x$; at a prime not dividing $c'$, where the residue field has at least
three elements, choose a unit $u_2$ with $u_2\not\equiv-x$ and put
$u_1=x+u_2$.  Hence $C_{c'b}^*\lambda=C_{u_1}^*\lambda-C_{u_2}^*\lambda\in
\mathcal H$ for all $b\in A$ and $\lambda\in\mathcal H\cap\Delta^n$.  The
subgroup $\Gamma'$ generated by these points is infinite, because
$\lambda\mapsto C_{c'}^*\lambda$ has finite kernel on $\Delta^n$, and it is
stable under $C_\theta^*$, because $C_\theta^*C_{c'b}^*=C_{c'b\theta}^*$.  Its
Zariski closure lies in $\mathcal H$; let $J$ be its identity component, a
connected closed subgroup of positive dimension.  The map
$C_\theta^*(z)=\theta z+z^{1/q}$ on $B^n$ is the composite of a morphism with
the inverse of the $q$-power map, which is a homeomorphism for the Zariski
topology, so it is continuous for the Zariski topology; as it is additive and
preserves $\Gamma'$, it maps the closure of $\Gamma'$ into itself and the
connected set $J$, which contains $0$, into $J$.

\emph{Step 4: an adjoint column in $J$.}  By \Cref{lem:vector}, $J=M(B^j)$ for
a matrix $M$ over $B[\tau]$ with a left inverse $M'$ over $B[\tau]$, and $j\ge1$.
For $t\in B^j$ we have $C_\theta^*M(t)=M(M'C_\theta^*M(t))$, and since
$B[\tau,\tau^{-1}]$ acts faithfully on the infinite field $B$, $C_\theta^*M=MN$
in matrices over $B[\tau,\tau^{-1}]$, with $N=M'C_\theta^*M$.  The matrix $M$
has rank $j$ over $\Drat$; after permuting coordinates, $M=\binom{M_1}{M_2}$ with
$M_1$ invertible over $\Drat$.  Comparing blocks gives
$C_\theta^*\Phi=\Phi C_\theta^*$ for $\Phi=M_2M_1^{-1}$, so by
\Cref{lem:centralizer} every entry of $\Phi$ is $C_{a}^*(C_{b}^*)^{-1}$ with
$a,b\in A$, $b\ne0$.  Let $b_0\ne0$ be the product of these denominators.  The
first column $\nu$ of $\binom{I}{\Phi}C_{b_0}^*$ has entries $C_{a_i}^*$ with
$a=(a_1,\dots,a_n)\in A^n$ and one entry $C_{b_0}^*$, so $a\ne0$.  Since
$\binom{I}{\Phi}=MM_1^{-1}$, we have $\nu=M\rho_0$ with $\rho_0=M'\nu$, a column
over $B[\tau,\tau^{-1}]$; so $\nu(z)=M(\rho_0(z))\in J$ for every $z\in B$.

\emph{Step 5: Artin--Schreier theory.}  Thus
$(C_{a_1}^*(z),\dots,C_{a_n}^*(z))\in\mathcal H$ for every $z\in B$, and by
\Cref{lem:pairing}(e), $zC_a(y)\in\AS(L)$ for every $z\in B$.  By hypothesis
$Y=C_a(y)\notin B$, so $Y$ is transcendental over $B$.  For $z\in
B\smallsetminus\{0\}$, $zY\notin\AS(B(Y))$: at the place $Y=\infty$, $zY$ has a
simple pole, while an element of $\AS(B(Y))$ either has no pole there or has
a pole of order divisible by $p$.  So $z\mapsto zY$ is an injective
$\Fp$-linear map from the infinite field $B$ into the kernel of
$B(Y)/\AS(B(Y))\to L/\AS(L)$.  This kernel is finite: if $x_1,\dots,x_r\in
B(Y)$ have $\Fp$-independent classes in it, choose $h_i\in L$ with
$h_i^p-h_i=x_i$; the field $B(Y)(h_1,\dots,h_r)$ has degree $p^r$ over $B(Y)$
by Artin--Schreier theory \cite[VI, \S8]{Lan02}, and it lies in the relative
algebraic closure of $B(Y)$ in $L$, which is finite over $B(Y)$ because $L$ is
finitely generated.
This contradiction shows that $\mathcal H\cap\Delta^n$ is finite.
\end{proof}

\subsection{Matching division points}
\begin{lemma}\label{lem:match}
Let $B$ be analytically closed, and let $b\in\Ci^m$ and $x\in\Ci^n$ be such
that $(b,x)$ is $k$-linearly independent modulo $B$.  There is a nonzero
$a_*\in A$ with the following property.  Let $D=B+\sum_ikb_i$, let $D'$ be a
domain, and let $\sigma\colon L_D\to L_{D'}$ be a field isomorphism over $B$
with $\sigma(D)=D'$ and $\sigma(e(d))=e(\sigma(d))$ for $d\in D$.  Let
$\tilde\sigma\colon F_D\to F_{D'}$ extend $\sigma$, let $x'\in\Ci^n$, and let
\[
  \psi_0\colon F_D\bigl(x/a_*,e(x/a_*)\bigr)\to F_{D'}\bigl(x'/a_*,e(x'/a_*)\bigr)
\]
be a field isomorphism extending $\tilde\sigma$ with $\psi_0(x/a_*)=x'/a_*$
and $\psi_0(e(x/a_*))=e(x'/a_*)$.  Put $D_1=D+\sum_ikx_i$ and
$D_1'=D'+\sum_ikx'_i$.  Then there is a field isomorphism
$\sigma_1\colon L_{D_1}\to L_{D_1'}$ extending $\sigma$ with $\sigma_1(x)=x'$,
$\sigma_1(D_1)=D_1'$ and $\sigma_1(e(d))=e(\sigma_1(d))$ for $d\in D_1$.
\end{lemma}

\begin{proof}
Let $u=(b,x)$, $L=B(u,e(u))$ and $y=e(u)$.  For nonzero $a'\in A^{m+n}$,
$C_{a'}(y)=e(a'\cdot u)\notin B$, since otherwise $a'\cdot u\in
e^{-1}(B)\subseteq B$.  The family $(e(u/c))_c$ is a coherent system of
division points of $y$ in $\Ci$.  By \Cref{thm:kummer} the image of its Kummer
map $\Kum$ is open, so it contains the kernel of $T_C^{m+n}\to
C[a_*]^{m+n}$ for some nonzero $a_*\in A$.  Note that $a_*$ depends only on
$(b,x)$.

Now let $D',\sigma,\tilde\sigma,x',\psi_0$ be given, and let $\Omega$ and
$\Omega'$ be the algebraic closures in $\Ci$ of the source and target of
$\psi_0$.  By \Cref{lem:predim}(a), $\Omega$ is an algebraic closure of $L$.
Extend $\psi_0$ to an isomorphism $\psi\colon\Omega\to\Omega'$; it fixes $B$,
hence all Carlitz torsion.  For $c\in A\smallsetminus\{0\}$, $\psi(e(x/c))$ is
a root of $C_c(Y)=\psi(e(x))=\psi(C_{a_*}(e(x/a_*)))=e(x')$, so
$\varepsilon_c=\psi(e(x/c))-e(x'/c)\in C[c]^n$; the $\varepsilon_c$ form an
element $\varepsilon\in T_C^n$ with $\varepsilon_{a_*}=0$.  For the first
block, $e(b/c)\in L_D$ and $\psi(e(b/c))=\sigma(e(b/c))=e(\sigma(b)/c)$.
Hence there is $g\in\Gal(L^{\mathrm{sep}}/L)$ with $\Kum(g)=(0,-\varepsilon)$.
Extend $g$ to an automorphism of $\Omega$ over $L$.  It fixes $B$, $b/c$,
$x/c$ and $e(b/c)$ for all $c$, so it fixes $L_D$, and
$g(e(x/c))=e(x/c)-\varepsilon_c$, so it maps $L_{D_1}$ onto itself.  Let
$\sigma_1=(\psi\circ g)|_{L_{D_1}}$.  Then $\sigma_1$ extends $\sigma$,
$\sigma_1(x/c)=x'/c$, and
$\sigma_1(e(x/c))=e(x'/c)+\varepsilon_c-\varepsilon_c=e(x'/c)$ for all $c$.
Since $L_{D_1}$ is generated over $L_D$ by the $x/c$ and $e(x/c)$, and
$L_{D'_1}$ over $L_{D'}$ by the $x'/c$ and $e(x'/c)$, $\sigma_1$ is an
isomorphism onto $L_{D'_1}$ with $\sigma_1(D_1)=D'_1$.  Finally, every $d\in
D_1$ is $d_0+\sum_i(a_i/c)x_i$ with $d_0\in D$, $a_i\in A$, and
$e(d)=e(d_0)+\sum_iC_{a_i}(e(x_i/c))$, which $\sigma_1$ maps to
$e(\sigma(d_0))+\sum_iC_{a_i}(e(x'_i/c))=e(\sigma_1(d))$.
\end{proof}

\section{Genericity for moving loci}
\label{sec:moving}

\subsection{A specialization lemma for formal fibres}
Let $\Lambda$ be an integral domain with fraction field $K_\Lambda$, and let
$Z=(Z_1,\dots,Z_\ell)$.  For an ideal $\mathfrak J\subseteq K_\Lambda[[Z]]$ and
a series $g$, write $\mathfrak J:g^\infty=\bigcup_N(\mathfrak J:g^N)$.  For a
ring homomorphism $\varphi\colon\Lambda\to\Omega$ to a field and series with
coefficients in $\Lambda$, we write $\varphi$ also for its coefficientwise
extension to power series.
We use the division of power series of \Cref{sec:Ax} (before \Cref{lem:formal}) over the field
$K=K_\Lambda$: if $G_1,\dots,G_{j_0}$ form a standard basis of an ideal of
$K_\Lambda[[Z]]$ with leading coefficients $1$, then division by them
gives quotients and a remainder whose coefficients lie in the subring of
$K_\Lambda$ generated by the coefficients of the dividend and of the $G_j$
\ref{Div1}, the quotients of a series of order $o$ have order at
least $o-\max_j\operatorname{ord}G_j$ \ref{Div2}, and the remainder of an
element of the ideal is $0$ \ref{Div3}.

\begin{lemma}\label{lem:spec}
Let $\Lambda$ be a finitely generated algebra over a field which is an integral
domain, let $\beta_1,\dots,\beta_\nu$ and $g$ be power series in $Z$ with
coefficients in $\Lambda$, and let $\mathfrak J$ be the ideal of
$K_\Lambda[[Z]]$ generated by the $\beta_k$.  Suppose that
$\dim K_\Lambda[[Z]]/(\mathfrak J:g^\infty)<h$.  Then there is a nonzero
$\lambda_0\in\Lambda$ such that for every homomorphism $\varphi\colon\Lambda\to
\Omega$ to a field with $\varphi(\lambda_0)\ne0$, the ideal $\mathfrak J_\varphi$
of $\Omega[[Z]]$ generated by the $\varphi(\beta_k)$ satisfies
$\dim\Omega[[Z]]/(\mathfrak J_\varphi:\varphi(g)^\infty)<h$.
\end{lemma}

\begin{proof}
Choose $N$ with $\mathfrak J:g^\infty=\mathfrak J:g^N=:\mathfrak Q$, and fix a
local degree ordering.  The Krull dimension of $K_\Lambda[[Z]]/\mathfrak Q$
equals that of $K_\Lambda[[Z]]$ modulo the ideal generated by the leading
monomials of $\mathfrak Q$, since the two have the same Hilbert--Samuel
function \cite[Chapter~5]{GP08}.
Choose $f_1,\dots,f_{\iota_0}\in\mathfrak Q$, with leading coefficient $1$,
whose leading monomials generate that monomial ideal, and write
$g^Nf_\iota=\sum_kc_{\iota k}\beta_k$ with $c_{\iota k}\in K_\Lambda[[Z]]$.

Let $\mathfrak B=(\beta_1,\dots,\beta_\nu,g^N)$.  A standard basis of
$\mathfrak B$ can be chosen whose elements are combinations of
$\beta_1,\dots,\beta_\nu,g^N$ with \emph{polynomial} coefficients: truncating
the coefficients of a combination far enough does not change its leading
monomial.  Normalize the leading coefficients to $1$.  Only finitely many
elements of $K_\Lambda$ occur as coefficients of these polynomials and as
inverses of the leading coefficients; let $\lambda_1\in\Lambda$ be a common
denominator.  Fix $\iota$ and a large integer $T_0$, and let $f^{\le}$ and
$c_k^{\le}$ be the truncations of $f_\iota$ and $c_{\iota k}$ at degree $T_0$.
The residual
\[
  \epsilon=\sum_kc_k^{\le}\beta_k-g^Nf^{\le}
  =-\sum_k(c_{\iota k}-c_k^{\le})\beta_k+g^N(f_\iota-f^{\le})
\]
lies in $\mathfrak B$, has order greater than $T_0$, and has coefficients in
$\Lambda[\lambda_2^{-1}]$ for some nonzero $\lambda_2$ (the denominators of the
finitely many coefficients of the truncations).  Division of $\epsilon$ by the
standard basis writes $\epsilon=\sum_k q_k\beta_k-q_0g^N$ with coefficients in
$\Lambda[(\lambda_1\lambda_2)^{-1}]$ and $q_0,\dots,q_\nu$ of order at least
$T_0-O(1)$.  Then $f'_\iota=f^{\le}-q_0$ satisfies
$g^Nf'_\iota=\sum_k(c_k^{\le}-q_k)\beta_k$, has the same leading monomial as
$f_\iota$ with coefficient $1$ if $T_0$ is large, and all coefficients
involved lie in $\Lambda[(\lambda_1\lambda_2)^{-1}]$.  Do this for every $\iota$
and let $\lambda_0$ be the product of the denominators.  For $\varphi$ with
$\varphi(\lambda_0)\ne0$, applying $\varphi$ gives
$\varphi(f'_\iota)\in\mathfrak J_\varphi:\varphi(g)^N$ with the same leading
monomials.  Hence the leading monomials of
$\mathfrak J_\varphi:\varphi(g)^\infty\supseteq\mathfrak J_\varphi:\varphi(g)^N$
contain those of $\mathfrak Q$, and its dimension is at most
$\dim K_\Lambda[[Z]]/\mathfrak Q<h$.
\end{proof}

\subsection{The genericity theorem}
Let $B$ be analytically closed and countable.  For $N\ge1$ write points of
$\Ci^{2N}$ as $(X,Y)$ with $X,Y\in\Ci^N$.

\begin{definition}\label{def:liefree}
Let $U\subseteq\Ci^{2N}$ be an irreducible Zariski-closed set defined over
$B$, with generic point $(u,v)$ over $B$.  We say that $U$ is \emph{Lie-free}
if $a\cdot u\notin B$ for every nonzero $a\in A^N$; equivalently, no nonzero
$A$-linear form $a\cdot X$ is constant on $U$.
\end{definition}

\begin{theorem}\label{thm:moving}
Assume that $(\Ci,e)$ is exponentially-algebraically closed.  Let $B$ be a
countable analytically closed field, let $D$ be a strong domain, let
$b\in\Ci^m$ be a $k$-basis of $D$ modulo $B$, and put $d=\delta(D/B)$.  Let
$V\subseteq\Ci^{2n}$, $n\ge1$, be an irreducible Zariski-closed set defined
over $F_D$, of critical dimension, free and rotund, let $(\zeta,\eta)\in
\Ci^{2n}$ be a generic point of $V$ over $F_D$, and let
\[
  U=\Loc_B\bigl(b,\zeta,e(b),\eta\bigr)\subseteq\Ci^{2(m+n)},
\]
with coordinates grouped as (inputs, outputs).  Then $U$ is irreducible of
dimension $m+n+d$.  Suppose that $U$ is Lie-free and that
\begin{equation}\label{eq:strict}
  \dim\overline{[M](U)}\ \ge\ \rk_kM+1
\end{equation}
for every matrix $M$ over $A$ with $m+n$ columns and $\rk_kM\ge1$.  Then $V$ has
a graph point $(z,e(z))$ with $z$ $k$-linearly independent modulo $D$, and
every such graph point is generic in $V$ over $F_D$.
\end{theorem}

The field $F_D$ is countable, so generic points over it exist in $\Ci$.
Without strictness the conclusion fails: by
\cite[Example~2.2]{Bak26} the set $V=\{Y=X\}$, $n=1$, is free, rotund and of
critical dimension, and all of its graph points lie in $B$: the nonzero
function $e(w)-w$ has finitely many zeros on each disc \cite{BGR84}
(the one-variable Tate algebra is a Noetherian domain of dimension one
\cite[Theorem~1.1.5]{ConB08}, so its quotient by a nonzero element is
Artinian and has finitely many maximal ideals), so each
solution of $e(z)=z$ is an isolated point of $X_{\Sigma,j}$ for
$\Sigma=\{Y-X\}$, and lies in $B$ by \Cref{def:closed}(ii).  Here $D=B$,
and~\eqref{eq:strict} fails for $M=(1)$.

\begin{proof}
Put $N=m+n$.  Since $F_D$ is algebraic over $B(b,e(b))$ (\Cref{lem:predim}(a))
and $(\zeta,\eta)$ has transcendence degree $n$ over $F_D$,
$\trdeg_BB(b,\zeta,e(b),\eta)=(m+d)+n$, and $U$, the locus of one point over
the algebraically closed field $B$, is irreducible of dimension $N+d$.

\emph{Graph points.}  By \Cref{cor:density} the graph points of $V$ are
Zariski dense in $V$.  Suppose that no graph point $(z,e(z))$ of $V$ has $z$
linearly independent modulo $D$.  For each graph point $(z_i,e(z_i))$ of $V$
let
\[
  w_i=(u_i,v_i)=(b,z_i,e(b),e(z_i)),\qquad
  R_i=\{r\in k^N:r\cdot u_i\in B\},\qquad r_i=\dim_kR_i .
\]
Since $b$ is independent modulo $B$ and $z_i$ is dependent modulo $D$,
$r_i\ge1$.  Each $w_i$ lies in $U$: a polynomial over $B$ vanishing at
$(b,\zeta,e(b),\eta)$ gives, after substituting $(b,e(b))$, a polynomial over
$F_D$ vanishing at the generic point of $V$, hence on $V$.  The $w_i$ are
dense in $U$ for the Zariski topology over $B$, whose closed sets are the
zero sets of polynomials over $B$: a polynomial over $B$ vanishing at all
$w_i$ gives a polynomial over $F_D$ vanishing at all graph points of $V$, hence
on $V$ and at $(\zeta,\eta)$.  As $U$ is irreducible, there is $r\ge1$ such that the $w_i$ with $r_i=r$ are
dense in $U$ for the Zariski topology over $B$; from now on $i$ ranges over
these.
For each $i$ choose a matrix $M_i$ over $A$ with $r$ rows forming a $k$-basis
of $R_i$.

Let $W_i=\Loc_B(w_i)$ and $h=N-r+d$.  With $D_i=D+\sum_jkz_{i,j}$ we have
$\dim_k(D_i/B)=N-r$, so by strength of $D$,
\[
  \dim W_i=\trdeg_BL_{D_i}=\delta(D_i/B)+N-r\ \ge\ d+N-r=h .
\]
The point $w_i$ satisfies $M_iX=M_iu_i\in B^r$ and
$C_{M_i}(Y)=e(M_iu_i)\in B^r$, equations over $B$; so $W_i$ lies in the fibre
of $[M_i]$ through $w_i$.  Since $w_i$ is a generic point of $W_i$ over the
perfect field $B$, it is a smooth point, and the formal germ of $W_i$ at $w_i$
is irreducible of dimension $\dim W_i$.

\emph{A family of formal fibres.}  Let $T$ be an irreducible component of the
Zariski closure over $B$ of the set of pairs $(w_i,M_i)$ in
$\Ci^{2N}\times\Ci^{r\times N}$ whose projection to $\Ci^{2N}$ is dominant onto
$U$; it exists because the $w_i$ are dense in $U$ over $B$, and the pairs
lying in $T$ are dense in $T$ for the Zariski topology over $B$.  Let
$\Lambda$ be the coordinate ring over $B$ of an affine open subset of $T$,
defined over $B$, containing a set of the pairs that is dense over $B$, let
$(w,M)$ be its generic point, and let $\Kb$ be an algebraic closure of the
function field $K_\Lambda=B(T)$.  Then $w$ is a generic point of $U$ over $B$.
Let $\log(Y)=\sum_jc_jY^{q^j}\in k[[Y]]$ be the formal inverse of $e$; it is
additive, $\log(C_a(Y))=a\log(Y)$ for $a\in A$ since $e(az)=C_a(e(z))$, and
$\log(Y)=Y\cdot(\text{unit})$.  In increment variables $(X,Y)$ of length $N$
each, let $\mathfrak J\subseteq K_\Lambda[[X,Y]]$ be generated by
\begin{equation}\label{eq:family}
  P\bigl(w+(X,Y)\bigr)\ (P\text{ in a finite generating set of the ideal of }U),
  \qquad MX,\qquad M\log(Y),
\end{equation}
series with coefficients in $\Lambda$.  At an actual pair $(w_i,M_i)$ the
specialized ideal contains the equations of $U$ at $w_i$, $M_iX$, and
$M_i\log(Y)$, which generates the same ideal as $C_{M_i}(Y)$; so the formal
germ of $W_i$ at $w_i$, translated to $0$, lies in its zero set.

Let $S=\operatorname{rowspan}_{\Kb}(M)\cap k^N$ and $s=\dim_kS$.

\emph{Claim: some irreducible component $\mathcal W$ of the zero set of
$\mathfrak J\Kb[[X,Y]]$ has dimension at least $h$, and no $C_a(Y)$ with $a\in
A^N\smallsetminus S$ vanishes on it.}  Otherwise, choose for each of the
finitely many components of dimension at least $h$ a row $a_j\in
A^N\smallsetminus S$ with $C_{a_j}(Y)$ vanishing on it, and let
$g=\prod_jC_{a_j}(Y)$, which has coefficients in $k$.  Then
$\dim \Kb[[X,Y]]/(\mathfrak J\Kb[[X,Y]]:g^\infty)<h$, and the same holds over
$K_\Lambda$, because $\Kb[[X,Y]]$ is faithfully flat over $K_\Lambda[[X,Y]]$
and the Hilbert--Samuel function is unchanged by the extension.  By
\Cref{lem:spec} there is a nonempty open subset $T^0$ of $T$, defined over
$B$, on which the specialized saturated ideals have dimension less than $h$.
The matrix $M$ has rank $r$: the condition $\rk M_t\le r-1$ is closed on $T$
and fails at the pairs.  Since $a_j\notin S$ and $a_j\in k^N$,
$a_j\notin\operatorname{rowspan}_{\Kb}(M)$.  So the condition that the matrix
obtained from $M_t$ by appending the row $a_j$ has rank at most $r$, which is
closed and defined over $k$, fails at the generic point of $T$, hence on a
nonempty open subset of $T$ defined over $B$; where it fails,
$a_j\notin\operatorname{rowspan}(M_t)$.  Hence some actual pair $(w_i,M_i)$
lies in $T^0$ and has $a_j\notin\operatorname{rowspan}_{\Ci}(M_i)$, that is,
$a_j\notin R_i$, for all $j$.
The translated germ of $W_i$ has dimension at least $h$ and lies
in the zero set of the specialized ideal.  If $g$ vanished on it, some
$C_{a_j}(Y)$ would, so $C_{a_j}(Y)$ would be constant on $W_i$, with value
$C_{a_j}(v_i)=e(a_j\cdot u_i)$ in $B$ (as $W_i$ has points over $B$); then
$a_j\cdot u_i\in e^{-1}(B)\subseteq B$, that is, $a_j\in R_i$.  So the germ is
not contained in the zero set of $g$, and the specialized saturated ideal has
dimension at least $h$, a contradiction.  This proves the claim.

Let $Z_0=\Zcl_{\Kb}(\mathcal W)\subseteq\Kb^{2N}$, and write $U_{\Kb}$ for the
zero set in $\Kb^{2N}$ of the ideal of $U$.

\emph{Upper bound: $\dim Z_0\le N+d-s-1$.}  If $s>0$, let $M_S$ be a matrix
over $A$ whose rows form a basis of $S$.  On $\mathcal W$, $M_SX=0$ and
$M_S\log(Y)=0$, hence $C_{M_S}(Y)=0$.  So $Z_0$ lies in the translate by $-w$
of the fibre of $[M_S]$ on $U_{\Kb}$ through the generic point $w$, whose
dimension is $\dim U-\dim\overline{[M_S](U)}\le N+d-s-1$ by~\eqref{eq:strict}.
If $s=0$, let $\Lambda_0$ be the $B$-space of linear forms $\ell$ with
$\ell\cdot X$ constant on $U$.  If every row of $M$ were in
$\Lambda_0\otimes_B\Kb$, then, this being a closed condition on $T$ defined
over $B$, every row of every $M_i$ would lie in $\Lambda_0$, and a nonzero row
of $A^N$ would be constant on $U$, against Lie-freeness.  So some row $m_1$ of
$M$ is not constant on the irreducible set $U_{\Kb}$, and, writing $w=(u,v)$,
$Z_0$ lies in the translate of $U_{\Kb}\cap\{m_1\cdot X=m_1\cdot u\}$, of
dimension at most $N+d-1$.

\emph{Lower bound: $\dim Z_0\ge N+d-s$.}  Choose $J\in GL_N(k)$ with entries
in $A$ whose first $s$ rows span $S$.  On $\mathcal W$ the first $s$
coordinates of $J\log(Y)=\log(C_J(Y))$ vanish.  Let $z'=(J\log(Y))_{>s}$, a
tuple of $N-s$ series.  No nonzero $k$-linear combination of the $z'_i$
vanishes on $\mathcal W$: it would give $C_{a}(Y)=0$ on $\mathcal W$ for a row
$a$ of $A^N$, a multiple of $(0,c)J$ with $c\ne0$, which is not in $S$.  The
equations $M\log(Y)=0$ put $z'$ in a $\Kb$-linear subspace
$\Pi\subseteq\Kb^{N-s}$ of dimension $N-r$: the row space of $MJ^{-1}$
contains the first $s$ unit rows, so its restriction to $\{\ell_{\le s}=0\}$
has rank $r-s$.  Apply \Cref{thm:Ax}, with $C=\Kb$, to the germ $\mathcal W'$, the image of $\mathcal W$ under
$(X,Y)\mapsto\bigl(z',e(z'),X,Y\bigr)$, where $e(z')=(C_J(Y))_{>s}$, with
$(X,Y)$ as the further coordinates.  It is isomorphic to $\mathcal W$, so
$\dim\mathcal W'=\dim\mathcal W\ge h$, and its Zariski closure lies in
$\{(\xi,\upsilon,X,Y):\xi\in\Pi,\ \upsilon=(C_J(Y))_{>s},\ (X,Y)\in Z_0\}$, of
dimension at most $(N-r)+\dim Z_0$.  Hence
\[
  (N-r)+\dim Z_0\ \ge\ (N-s)+h,\qquad\text{so}\qquad \dim Z_0\ge N+d-s .
\]
This contradicts the upper bound.  So $V$ has a graph point $(z,e(z))$ with
$z$ independent modulo $D$.

\emph{Genericity.}  For such $z$, $D'=D+\sum_jkz_j$ has $\dim_k(D'/D)=n$, and
strength of $D$ gives $\trdeg_{F_D}F_D(z,e(z))=\trdeg_{L_D}L_{D'}\ge n$; as
$(z,e(z))\in V$ and $\dim V=n$, equality holds.
\end{proof}

\section{The back-and-forth system and quasiminimality}
\label{sec:bf}

Fix a countable analytically closed field $B$.

\begin{definition}\label{def:partial}
Let $\mathcal S_B$ be the set of field isomorphisms $\sigma\colon L_D\to L_{D'}$
such that $D$ and $D'$ are strong domains, $\sigma$ is the identity on $B$,
$\sigma(D)=D'$, and $\sigma(e(d))=e(\sigma(d))$ for all $d\in D$.
\end{definition}

\begin{lemma}\label{lem:partial}
Let $D$ be a strong domain.
\begin{enumerate}[label=(\alph*)]
\item If $x,y\in F_D$ and $e(x)=y$, then $x\in D$.
\item If $\sigma\colon L_D\to L_{D'}$ is in $\mathcal S_B$, then $\sigma^{-1}\in
  \mathcal S_B$, and for $x,y\in L_D$, $e(x)=y$ if and only if
  $e(\sigma(x))=\sigma(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Otherwise $D+kx$ is a domain with
$\delta((D+kx)/D)=\trdeg_{L_D}L_D(x,e(x))-1=-1$, against strength.
(b) The first assertion is clear.  If $e(x)=y$ with $x,y\in L_D$, then $x\in
D$ by (a), so $e(\sigma(x))=\sigma(y)$.  The converse follows by applying this
to $\sigma^{-1}$, as $D'$ is strong.
\end{proof}

\begin{proposition}\label{prop:extend}
Assume that $(\Ci,e)$ is exponentially-algebraically closed.  Let
$\sigma\colon L_D\to L_{D'}$ be in $\mathcal S_B$, and let $D_1\supseteq D$ be a
strong domain.  Then $\sigma$ extends to some $\sigma_1\colon L_{D_1}\to
L_{D'_1}$ in $\mathcal S_B$.
\end{proposition}

\begin{proof}
We argue by induction on $\dim_k(D_1/D)$, for all $\sigma$ at once; the case
$D_1=D$ is trivial.  Let $b$ be a $k$-basis of $D$ modulo $B$ and $b'=\sigma(b)$,
a basis of $D'$ modulo $B$.  If there is a domain $D_0$ with $D\subsetneq
D_0\subsetneq D_1$ and $\delta(D_0/D)=0$, then $D_0$ is strong
(\Cref{lem:predim}(d)), and we extend $\sigma$ first to $L_{D_0}$ and then to
$L_{D_1}$ by induction.  Assume from now on that there is no such $D_0$.  In
each case below we produce a strong domain $D_2'$ and an extension of $\sigma$
to $L_{D_2}\to L_{D_2'}$ in $\mathcal S_B$ for a strong domain $D\subsetneq
D_2\subseteq D_1$; the induction then finishes the proof.

\emph{Case I: $\delta(D_1/D)>0$.}  Let $a\in D_1\smallsetminus D$.  Then
$0\le\delta((D+ka)/D)\le1$, and $\delta((D+ka)/D)=0$ is excluded (if $D+ka=D_1$ by
$\delta(D_1/D)>0$, otherwise by assumption); so $(a,e(a))$ is algebraically
independent over $L_D$.  The domain $D+ka$ is strong: for a domain
$D''\supseteq D+ka$, \Cref{lem:predim}(b) applied over $D$ and strength of $D_1$
give
\[
  \delta(D''/D)\ \ge\ \delta((D''+D_1)/D_1)+\delta((D''\cap D_1)/D)\ \ge\
  \delta((D''\cap D_1)/D)\ \ge\ 1,
\]
since $D''\cap D_1$ contains $D+ka$ and so either equals $D_1$ or is an
intermediate domain different from $D$; hence $\delta(D''/(D+ka))=
\delta(D''/D)-1\ge0$.  By \Cref{lem:countable} choose a countable analytically
closed field $B''\supseteq L_{D'}$, and choose $a'\in\Ci\smallsetminus B''$.  By
\Cref{lem:strict} over $B''$, $(a',e(a'))$ is algebraically independent over
$B''\supseteq F_{D'}$, so $\delta((D'+ka')/D')=1$; and $D'+ka'$ is strong, since
for a domain $D''\supseteq D'+ka'$, \Cref{lem:predim}(c) with $B'=B''$ and
strength of $D'$ give $\delta(D''/D')\ge1$, that is,
$\delta(D''/(D'+ka'))\ge0$.  Let $a_*$ be given by
\Cref{lem:match} for $(b,a)$, let $\tilde\sigma\colon F_D\to F_{D'}$ extend
$\sigma$, and let $\psi_0$ extend $\tilde\sigma$ by $a/a_*\mapsto a'/a_*$,
$e(a/a_*)\mapsto e(a'/a_*)$; this is possible because both pairs are
algebraically independent over $F_D$ and $F_{D'}$ respectively.  \Cref{lem:match}
gives the required extension to $L_{D+ka}\to L_{D'+ka'}$.

\emph{Case II: $\delta(D_1/D)=0$.}  Let $x\in\Ci^n$ be a $k$-basis of $D_1$
modulo $D$, $n\ge1$, let $a_*$ be given by \Cref{lem:match} for $(b,x)$, and
let $\tilde\sigma\colon F_D\to F_{D'}$ extend $\sigma$.  Let
$V=\Loc_{F_D}(x/a_*,e(x/a_*))$, an irreducible Zariski-closed set defined over
the algebraically closed field $F_D$.  Its dimension is
$\trdeg_{L_D}L_{D_1}=n+\delta(D_1/D)=n$.  For an $n\times n$ matrix $M$ over
$A$ of rank $\rho$, the domain $D_M=D+\sum_ik(Mx)_i$ satisfies
$\dim_k(D_M/D)=\rho$, and
$\dim\overline{[M](V)}=\trdeg_{F_D}F_D(Mx/a_*,e(Mx/a_*))=\delta(D_M/D)+\rho$.
By strength of $D$ this is at least $\rho$, so $V$ is rotund; and if
$0<\rho<n$, then $D\subsetneq D_M\subsetneq D_1$, so $\delta(D_M/D)\ge1$.  In
particular, if $n\ge2$, then for a nonzero $a\in A^n$ the matrix with first
row $a$ and other rows $0$ shows that $a\cdot x/a_*$ and $e(a\cdot x/a_*)$ are
transcendental over $F_D$, so $V$ is free.

\emph{Subcase $n=1$ and $x/a_*\in F_D$.}  Put $x'=a_*\tilde\sigma(x/a_*)$.
If $x'\in D'$, then $x=\sigma^{-1}(x')\in D$, which is false; so
$\delta((D'+kx')/D')=\trdeg_{F_{D'}}F_{D'}(e(x'/a_*))-1\ge0$ by strength of $D'$,
and $e(x'/a_*)$ is transcendental over $F_{D'}$.  As $\dim V=1$,
$e(x/a_*)$ is transcendental over $F_D$, and $\psi_0$ extends $\tilde\sigma$
by $e(x/a_*)\mapsto e(x'/a_*)$.

\emph{Subcase $n=1$ and $e(x/a_*)\in F_D$.}  Choose $x''\in\Ci$ with
$e(x'')=\tilde\sigma(e(x/a_*))$ and put $x'=a_*x''$.  If $x''\in D'$, then
$e(x/a_*)=\tilde\sigma^{-1}(e(x''))=e(\sigma^{-1}(x''))$, so
$x/a_*-\sigma^{-1}(x'')\in\pit A\subseteq B\subseteq D$, and $x\in D$, which is
false.  So $x''\notin D'$, and strength of $D'$ makes $x''$ transcendental over
$F_{D'}$, while $x/a_*$ is transcendental over $F_D$; $\psi_0$ extends
$\tilde\sigma$ by $x/a_*\mapsto x''$.

\emph{Subcase: $V$ is free.}  This covers $n\ge2$ and the remaining case
$n=1$.  Let $V'$ be the image of $V$ under $\tilde\sigma$, defined by applying
$\tilde\sigma$ to the coefficients of defining equations; since $\tilde\sigma$
fixes $A$, $V'$ is irreducible, of critical dimension, free and rotund.  Let
$(\zeta,\eta)$ be a generic point of $V'$ over $F_{D'}$.  Then $\tilde\sigma$
extends to an isomorphism $F_D(x/a_*,e(x/a_*))\to F_{D'}(\zeta,\eta)$ mapping
$(x/a_*,e(x/a_*))$ to $(\zeta,\eta)$, which fixes $B$ and maps $(b,e(b))$ to
$(b',e(b'))$; hence
\[
  \Loc_B(b',\zeta,e(b'),\eta)=\Loc_B\bigl(u,e(u)\bigr)=:U,\qquad u=(b,x/a_*).
\]
The tuple $u$ is $k$-linearly independent modulo $B$, so $U$ is Lie-free, and
for every matrix $M$ over $A$ with $m+n$ columns and $\rk_kM\ge1$,
\Cref{lem:strict} gives
$\dim\overline{[M](U)}=\trdeg_BB(Mu,e(Mu))\ge\rk_kM+1$.  Moreover
$\delta(D'/B)=\delta(D/B)$, as $\sigma$ is an isomorphism over $B$.  By
\Cref{thm:moving}, applied to $D'$, $b'$ and $V'$, there is $z$ with
$(z,e(z))\in V'$, $z$ independent modulo $D'$ and generic in $V'$ over
$F_{D'}$.  Put $x'=a_*z$; then $\psi_0$ extends $\tilde\sigma$ by
$(x/a_*,e(x/a_*))\mapsto(z,e(z))$.

In each subcase \Cref{lem:match} gives an extension
$\sigma_1\colon L_{D_1}\to L_{D'_1}$ of $\sigma$ in which $D'_1=D'+\sum_ikx'_i$,
$\sigma_1(D_1)=D'_1$ and $\sigma_1$ commutes with $e$ on $D_1$.  Finally
$\delta(D'_1/D')=\trdeg_{F_{D'}}F_{D'}(x'/a_*,e(x'/a_*))-n=0$, so $D'_1$ is
strong by \Cref{lem:predim}(d), and $\sigma_1\in\mathcal S_B$.
\end{proof}

\begin{theorem}\label{thm:A}
If $(\Ci,e)$ is exponentially-algebraically closed, then the structure
$(\Ci;+,\cdot,e)$ is quasiminimal: every subset of $\Ci$ that is definable,
with parameters, by a first-order formula in the language of rings expanded by
a unary function symbol for $e$ is countable or co-countable.
\end{theorem}

\begin{proof}
Let $X\subseteq\Ci$ be defined by a formula $\varphi(x,\bar c)$ with parameters
$\bar c$.  By \Cref{lem:countable} there is a countable analytically closed
field $B$ containing $\bar c$.  Let $\mathcal L_B$ be the language of rings
with a binary relation symbol interpreted as the graph $\Gamma_e$ of $e$ and
with a constant symbol for each element of $B$, and let $\mathfrak M$ be the
corresponding expansion of $\Ci$.  The set $X$ is defined in $\mathfrak M$ by
an $\mathcal L_B$-formula $\varphi'(x)$ without further parameters.

\emph{A one-element extension.}  Let $a,a'\in\Ci\smallsetminus B$.  By
\Cref{lem:strict}, $(a,e(a))$ is algebraically independent over $B$, so
$\delta((B+ka)/B)=1$, and $B+ka$ is strong, since $\delta(D''/B)\ge1$ for every
domain $D''\ne B$; the same holds for $a'$.  Let $a_*$ be given by
\Cref{lem:match} for $(a)$, with $D=D'=B$, $\sigma=\tilde\sigma$ the identity
of $B=L_B=F_B$, and $\psi_0$ the isomorphism over $B$ with $a/a_*\mapsto a'/a_*$
and $e(a/a_*)\mapsto e(a'/a_*)$, which exists because both pairs are
algebraically independent over $B$.  The lemma gives $\sigma\in\mathcal S_B$
with $\sigma(a)=a'$.

\emph{The back-and-forth system.}  Let $\mathcal I$ be the set of maps
$\bar c'\mapsto\sigma(\bar c')$, where $\sigma\in\mathcal S_B$ and $\bar c'$ is a
finite tuple from the domain of $\sigma$.  Each such map is a partial
isomorphism of $\mathfrak M$: atomic $\mathcal L_B$-formulas are equations
between polynomials over $B$ and instances of $\Gamma_e$, which $\sigma$
preserves by \Cref{lem:partial}(b).  The set $\mathcal I$ is nonempty, as the
identity of $B$ lies in $\mathcal S_B$ (\Cref{lem:predim}(d)).  Given
$\sigma\colon L_D\to L_{D'}$ in $\mathcal S_B$ and $c\in\Ci$, let $D_1$ be a
strong domain containing $D+kc$ (\Cref{lem:predim}(d)); by
\Cref{prop:extend} $\sigma$ extends to $L_{D_1}\ni c$.  Applying this to
$\sigma^{-1}$ (\Cref{lem:partial}(b)) gives the back condition.  So
$\mathcal I$ is a back-and-forth system, and by Karp's theorem \cite{Kar65}
every map in $\mathcal I$ preserves all formulas of
$\mathcal L_{B,\infty\omega}$, in particular all first-order
$\mathcal L_B$-formulas.

\emph{Conclusion.}  For $a,a'\notin B$ the map $a\mapsto a'$ lies in
$\mathcal I$, so $\mathfrak M\models\varphi'(a)$ if and only if
$\mathfrak M\models\varphi'(a')$.  Hence $X\smallsetminus B$ is empty or equal to
$\Ci\smallsetminus B$, and since $B$ is countable, $X$ is countable or
co-countable.
\end{proof}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}